\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[final,expansion=false]{microtype}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi

\hypersetup{
  pdftitle={Graph knots in rational concordance and the slice-ribbon conjecture},
  pdfauthor={Fereydoun Memarzanjany}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cs}{\mathbin{\#}}
\newcommand{\wh}{\widehat}
\newcommand{\wt}{\widetilde}
\newcommand{\eps}{\varepsilon}
\newcommand{\ov}{\overline}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Sign}{Sign}
\DeclareMathOperator{\ang}{ang}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lk}{lk}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\rad}{rad}

\begin{document}
\raggedbottom
\setlength{\emergencystretch}{1.2em}

\title[Graph knots in rational concordance]{Graph knots in rational concordance\\ and the slice--ribbon conjecture}
\author{Fereydoun Memarzanjany}
\date{January 2027}

\begin{abstract}
A graph knot in the three-sphere is built from the unknot by zero-framed cabling and connected sum. We give a recursive cancellation rule on cable forests. A graph knot bounds a properly embedded locally flat disk in a compact connected oriented topological rational homology four-ball with boundary the three-sphere exactly when its forest reduces to the empty forest. Each reduction to the empty forest constructs a smooth ribbon disk in the standard four-ball. The proof uses equivariant signatures to distinguish rational twists that have the same rotation modulo one. The subgroups generated by graph knots in smooth, locally flat and rational concordance are naturally isomorphic and free abelian on reduced trees up to sign. For each $a\ge 2$, $(a,1)$-cabling fails to be additive on every pair of nonslice graph knots.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Which knots that bound a smooth disk also bound one with no local maxima of the radius? This is the smooth form of Fox's slice--ribbon problem \cite[Problem~25, p.~173]{Fox1962}. For a knot built by cabling and connected sum, one can try canceling a summand against its reversed mirror. The order of the operations matters. For instance, a cancellation inside a cable need not survive if we cable the two summands separately. We ask whether these elementary cancellations, made in the right order, account for every slice graph knot.

There are two reasons to expect a difficult converse. Miyazaki's obstruction for sums of iterated torus knots rules out ribbonness of a nonempty sum left after inverse pairs have been removed \cite[Corollary~8.4]{Miyazaki1994}, as explained in \cite[p.~765]{CKP2023}. However, Livingston and Melvin found relations in algebraic concordance \cite[pp.~179--180]{LM1983}. Even for algebraic knots, Rudolph's 1976 independence question \cite{Rudolph1976} has separate smooth and locally flat formulations \cite[Problem~1.39 and Remarks~(1)--(2)]{BKR2026}. The second difficulty comes from satellite operations. Miller asked whether $(a,1)$-cabling induces a homomorphism on locally flat concordance for $a>1$ \cite[Problem~4.7]{Miller2023}. The known smooth obstruction after \cite[Theorem~5.1]{Miller2023} uses knot Floer homology. See also \cite[pp.~93--94]{JKM2026} for the general satellite question.

We prove a criterion even for locally flat disks in rational homology balls. Consider the right-handed trefoil $T$. In the sum $C_{2,1}(T)\cs C_{2,1}(-T)$ the outer torus factors are unknots. To test whether these two trees are opposites, we must compare the actual entry shear $+1/2$ of the second tree with the required inverse shear $-1/2$. These have the same rotation modulo one. Both actual entry shears are positive. We recover their sum as a rational number using a finite cover of the infinite cyclic cover of a putative disk exterior. Separating circles on the fiber then have central holonomy, and on finite cyclic quotients of the new cover the smooth equivariant signature theorem bounds a sum of integer twists. Varying the quotient forces an exact equality.

\subsection*{Conventions and reduction}
Throughout, $S^3=\{(z_1,z_2)\in\C^2:|z_1|^2+|z_2|^2=1\}$ carries the boundary orientation of the unit four-ball $B^4\subset\C^2$, with the outward normal placed first. For any oriented manifold $N$, we write $\ov{N}$ for $N$ with the opposite orientation, reserving the minus sign on knots exclusively for the concordance inverse. Write $S^1=\{z\in\C:|z|=1\}$ oriented counterclockwise, $D^2_R=\{w\in\C:|w|\le R\}$, $D^2=D^2_1$, $e(u)=\exp(2\pi i u)$, and $\ang\colon\C^\times\to\R/\Z$ for argument measured in turns, $\ang(r e(u))=u\bmod 1$.

\begin{definition}[Cables and graph knots]\label{def:graph-knots}
Let $U=S^1\times\{0\}\subset S^3$ be the oriented unknot, let $\sigma(z_1,z_2)=(z_1,\ov{z}_2)$ be mirror reflection on $S^3$, and for an oriented knot $K\subset S^3$ let $K^r$ denote $K$ with reversed curve orientation and $-K=(\sigma(K))^r$ its concordance inverse. A \emph{zero-framed tube} for $K$ is a smooth orientation-preserving embedding $T\colon S^1\times D^2\hookrightarrow S^3$ (where $S^1\times D^2$ is oriented by longitude, radius, and meridian, matching $\ang\zeta$, $\operatorname{Re} w$, $\operatorname{Im} w$) such that $\zeta\mapsto T(\zeta,0)$ parametrizes $K$ in the positive direction and the parallel push-off $\zeta\mapsto T(\zeta,r)$ has linking number $\lk_{S^3}(K,T(S^1\times\{r\}))=0$ for $0<r\le 1$.

For integers $a\ge 2$ and $b\in\Z$ with $\gcd(a,b)=1$ (explicitly allowing $b=\pm 1$), the \emph{$(a,b)$-cable} $C_{a,b}(K)$ is the oriented knot parametrized by
\[
  z\longmapsto T(z^a,rz^b),\qquad z\in S^1,\quad 0<r<1.
\]
Thus $a$ is the positive longitudinal winding and $b=\lk_{S^3}(K,C_{a,b}(K))$. Write $T_{a,b}=C_{a,b}(U)$. The \emph{graph knots} form the smallest class of oriented isotopy classes of knots in $S^3$ containing $U$ and closed under connected sum $\cs$ and cabling $C_{a,b}$ for all $a\ge 2$ and coprime $b\in\Z$.
\end{definition}

For the description by graph-manifold exteriors, see Baker, Motegi and Takata \cite[pp.~678, 691]{BMT2021}, citing Gordon \cite[Corollary~4.2]{Gordon1983}. We use only Definition~\ref{def:graph-knots}. Cabling depends only on the oriented knot and the specified framing. Indeed, one can shrink the tube, and the tubular neighbourhood theorem identifies tubes up to isotopy and a change of normal framing. The difference of oriented framings has integer degree equal to the change of linking number.

Three elementary symmetries govern cabling. First, if $T$ is a zero-framed tube for $K$, then $\wt{T}(\zeta,w)=\sigma(T(\ov{\zeta},w))$ reverses $\arg\zeta$ inside $S^1\times D^2$ and reflects $S^3$, hence is orientation-preserving, has core $-K$, and satisfies $\lk_{S^3}(-K,\wt{T}(S^1\times\{r\}))=-\lk_{S^3}(K^r,T(S^1\times\{r\})^r)=0$. Reparametrizing $\sigma(C_{a,b}(K))$ by $u=\ov{z}\in S^1$ reverses the curve orientation and gives $\sigma(T(\ov{u}^a,r\ov{u}^b))=\wt{T}(u^a,ru^{-b})$, so
\begin{equation}\label{eq:cable-inverse}
  -C_{a,b}(K)=C_{a,-b}(-K).
\end{equation}
Second, $T^r(\zeta,w)=T(\ov{\zeta},\ov{w})$ is a zero-framed tube for $K^r$, giving $C_{a,b}(K^r)=(C_{a,b}(K))^r$; since $U^r$ is isotopic to $U$ and $(K_1\cs K_2)^r$ is isotopic to $K_1^r\cs K_2^r$, induction shows that every graph knot $K$ is reversible ($K^r$ is orientedly isotopic to $K$). Third, in the standard zero-framed tube $(\zeta,w)\mapsto(\sqrt{1-h^2|w|^2}\,\zeta,hw)$, for $U$ with $1/\sqrt{2}<h<1$, $T_{a,b}$ is orientedly isotopic to $z\mapsto\tfrac{1}{\sqrt{2}}(z^a,z^b)$. When $|b|=1$, the second coordinate determines the point. The family $(t z^a,\sqrt{1-t^2}\,z^{\pm1})$ for $t$ decreasing from $1/\sqrt{2}$ to zero consists of embeddings and ends at a coordinate circle. The rotations below take it to $U$. When $|b|\ge 2$, the orthogonal maps $\tau_+(z_1,z_2)=(z_2,z_1)$ and $\tau_-(z_1,z_2)=(\ov{z}_2,\ov{z}_1)$ both have real determinant $+1$, hence lie in the connected group $\mathrm{SO}(4)$ and are smoothly isotopic to $\mathrm{id}_{S^3}$. Since $\ov{z}=z^{-1}$ on $S^1$, applying $\tau_+$ for $b>0$ and $\tau_-$ for $b<0$ (without reparametrizing $z\in S^1$) shows that $T_{a,b}$ is orientedly isotopic to $T_{|b|,\sgn(b)a}$.

\begin{definition}[Cable forests and reduction]\label{def:forest-reduction}
A \emph{cable forest} $\cF$ is a finite unordered multiset of rooted trees, where the empty forest $\varnothing$ represents $U$ and each tree has the form $(a,b)[\cG]$ for integers $a\ge 2$, $b\in\Z$ with $\gcd(a,b)=1$ and a companion cable forest $\cG$. The realized oriented knot $K(\cF)$ is the connected sum over the trees $(a,b)[\cG]\in\cF$ of $C_{a,b}(K(\cG))$. Negating the parameter $b$ at every node of $\cF$ yields $-\cF$, which realizes $-K(\cF)$ by \eqref{eq:cable-inverse}.

Define the \emph{reduced forest} $\rho(\cF)$ recursively from the leaves to the roots:
\begin{enumerate}
\item For a single tree $(a,b)[\cG]$, first compute $\rho(\cG)$. If $\rho(\cG)\ne\varnothing$, produce the single tree $(a,b)[\rho(\cG)]$.
\item If $\rho(\cG)=\varnothing$ and $|b|=1$, erase the tree (producing $\varnothing$). If $\rho(\cG)=\varnothing$ and $|b|\ge 2$, normalize the root to the terminal $(\min(a,|b|),\,\allowbreak\sgn(b)\max(a,|b|))[\varnothing]$ recording the unordered pair $\{a,|b|\}$ and sign $\sgn(b)\in\{1,-1\}$.
\item At each forest sum, cancel pairs of opposite trees $T$ and $-T$ (including opposite terminals) until no tree appears together with its negation.
\end{enumerate}
Since negation reverses the root sign $\sgn(b)\ne 0$, no tree equals its own negation: $T\ne -T$. In any multiset sum, canceling pairs $\{T,-T\}$ simply replaces the multiplicities $(m_+,m_-)$ of each opposite pair by $|m_+-m_-|$ copies of the surviving sign. Consequently, $\rho(\cF)$ is independent of the order of cancellations and satisfies $\rho(-\cF)=-\rho(\cF)$, and $\rho(\cF_1\sqcup -\cF_0)=\varnothing$ if and only if $\rho(\cF_1)=\rho(\cF_0)$.
\end{definition}

\begin{definition}[Rational sliceness, ribbon concordance, and rational concordance]\label{def:rational-slice}
An oriented knot $K\subset S^3$ is \emph{rationally slice} if there exist a compact connected oriented topological four-manifold $B$ with $H_*(B;\Q)\cong H_*(\mathrm{pt};\Q)$, an orientation-preserving homeomorphism $\partial B\cong S^3$, and a properly embedded locally flat two-disk $D\subset B$ meeting $\partial B$ along $K$; no condition is placed on $\pi_1(B)$. More generally, restricting Cha \cite[preprint, Definitions~2.1--2.2 and pp.~11--12]{Cha2007} to knots in the ordinary three-sphere, oriented knots $K_0,K_1\subset S^3$ are \emph{rationally concordant} ($K_0\sim_\Q K_1$) if there exist a compact connected oriented topological four-manifold $W$ with $\partial W\cong S^3_1\sqcup\ov{S^3_0}$ such that both boundary inclusions $S^3_i\hookrightarrow W$ induce isomorphisms on $H_*(-;\Q)$, and a properly embedded locally flat oriented annulus $A\subset W$ with $\partial A=K_1\sqcup\ov{K_0}$. Let $\mathcal{C}_{\mathrm{sm}}$, $\mathcal{C}_{\mathrm{top}}$, and $\mathcal{C}_\Q$ denote the abelian concordance groups of oriented knots in $S^3$ modulo smooth concordance in $S^3\times[0,1]$, locally flat concordance in $S^3\times[0,1]$, and rational concordance, respectively.

A properly embedded smooth disk $D\subset B^4$ with $\partial D=K$ (meeting $S^3$ orthogonally) is \emph{ribbon} if the squared-radius function $\|x\|^2|_D$ is Morse with no interior local maxima (only index-$0$ minima and index-$1$ saddles). Similarly, we write $K_0\le K_1$ if there is a smooth properly embedded oriented annulus $A\subset S^3\times[0,1]$, equal to $K_0\times[0,\delta]$ near $S^3\times\{0\}$ and $K_1\times[1-\delta,1]$ near $S^3\times\{1\}$, with boundary $K_1\sqcup\ov{K_0}$, such that on $A$ the height projection $H\colon S^3\times[0,1]\to[0,1]$ is Morse with only interior minima and saddles. In that case we speak of a smooth ribbon concordance \emph{from} $K_0$ \emph{to} $K_1$ in the direction of increasing height; we orient a product cobordism by height first. Agol \cite[p.~1]{Agol2022} writes the same inequality $K_0\le K_1$ while verbally calling the concordance from $K_1$ to $K_0$.
\end{definition}

\subsection*{Main results}

\begin{theorem}\label{thm:main}
For every cable forest $\cF$, the following statements are equivalent:
\begin{enumerate}
\item $K(\cF)$ is rationally slice.
\item $\rho(\cF)$ is empty.
\item $K(\cF)$ bounds a smooth ribbon disk in $B^4$.
\end{enumerate}
In particular, the slice--ribbon conjecture holds for graph knots.
\end{theorem}

\begin{remark}\label{rem:new-disk}
The implication $(2)\Rightarrow(3)$ constructs a new smooth ribbon disk in $B^4$ from the cancellation sequence of $\cF$; it does not smooth or ambient-isotope an arbitrary topological slice disk $D\subset B$. The hypothesis on graph knots matters. For the figure-eight knot $4_1$, the cable $C_{2,1}(4_1)$ is rationally slice by Kawauchi's construction \cite{Kawauchi2009}, also discussed in \cite[p.~1]{DKMPS}. Indeed $4_1$ is rationally slice by \cite[Theorem~1.5 and footnote~2]{KW}. Cable the resulting rational concordance to the unknot as in Section~\ref{sec:ribbon} and cap $T_{2,1}$. Miyazaki's Example~2 \cite{Miyazaki1994}, restated in \cite[Proposition~1.2]{KW}, obstructs homotopy ribbonness. Dai, Kang, Mallick, Park and Stoffregen \cite[Theorem~1.1]{DKMPS} prove smooth nonsliceness. These results concern a companion outside the class considered here.
\end{remark}

\begin{example}\label{ex:trefoil}
Let $T=T_{2,3}$ be the right-handed trefoil. For $C_{2,1}(T\cs -T)$, the companion reduces to $\varnothing$ and the planar root $(2,1)[\varnothing]$ disappears, giving a smooth ribbon knot. By contrast, in
\[
  C_{2,1}(T)\cs C_{2,1}(-T),
\]
the two trees $(2,1)[(2,3)[\varnothing]]$ and $(2,1)[(2,-3)[\varnothing]]$ both survive in $\rho$, because the negation of $(2,1)[(2,3)[\varnothing]]$ is $(2,-1)[(2,-3)[\varnothing]]$ rather than $(2,1)[(2,-3)[\varnothing]]$. Thus $C_{2,1}(T)\cs C_{2,1}(-T)$ is not rationally slice, whereas $C_{2,1}(T)\cs C_{2,-1}(-T)$ is smoothly ribbon. Detecting the rational difference between the outer twists $+1/2$ and $-1/2$ is indispensable here.
\end{example}

\begin{corollary}\label{cor:ribbon-order}
Two cable forests $\cF_0$ and $\cF_1$ realize rationally concordant knots if and only if $\rho(\cF_0)=\rho(\cF_1)$. When this holds, both knots admit smooth ribbon concordances $K(\rho(\cF_0))\le K(\cF_0)$ and $K(\rho(\cF_0))\le K(\cF_1)$, and $K(\rho(\cF_0))$ is the unique least representative up to isotopy among all graph knots in that rational concordance class with respect to the ribbon concordance partial order.
\end{corollary}

\begin{corollary}\label{cor:group-basis}
Let $\mathcal{C}_{\mathrm{sm}}^{\mathrm{gr}}$, $\mathcal{C}_{\mathrm{top}}^{\mathrm{gr}}$, and $\mathcal{C}_\Q^{\mathrm{gr}}$ be the subgroups of $\mathcal{C}_{\mathrm{sm}}$, $\mathcal{C}_{\mathrm{top}}$, and $\mathcal{C}_\Q$ generated by graph knots. The natural homomorphisms
\[
  \mathcal{C}_{\mathrm{sm}}^{\mathrm{gr}}\longrightarrow \mathcal{C}_{\mathrm{top}}^{\mathrm{gr}}\longrightarrow \mathcal{C}_\Q^{\mathrm{gr}}
\]
are isomorphisms onto a free abelian group, with an explicit basis consisting of:
\begin{enumerate}
\item the positive torus knots $T_{a,b}$ with $2\le a<b$ and $\gcd(a,b)=1$, and
\item the cables $C_{a,b}(J)$ with $a\ge 2$, $b>0$, and $\gcd(a,b)=1$, as $J$ ranges over the unique reduced graph-knot representatives $K(\cG)$ of all nonzero classes in $\mathcal{C}_\Q^{\mathrm{gr}}$ (that is, all nonempty reduced forests $\cG$).
\end{enumerate}
In particular, any family of pairwise non-isotopic nontrivial iterated torus knots containing no pair $\{K,-K\}$ is linearly independent in $\mathcal{C}_\Q$.
\end{corollary}

\begin{corollary}\label{cor:miller}
For every integer $a\ge 2$ and every pair $J,L$ of graph knots, neither smoothly slice, the knots
\[
  C_{a,1}(J\cs L)\qquad\text{and}\qquad C_{a,1}(J)\cs C_{a,1}(L)
\]
are not rationally concordant. In particular, $(a,1)$-cabling does not induce a homomorphism on $\mathcal{C}_{\mathrm{sm}}$, $\mathcal{C}_{\mathrm{top}}$, or $\mathcal{C}_\Q$ for any $a\ge 2$. Moreover, for any fixed graph knot $J$ that is not smoothly slice, the family $\{C_{a,1}(nJ):a\ge 2,\ n\in\Z\setminus\{0\}\}$ is linearly independent in $\mathcal{C}_\Q$.
\end{corollary}

\subsection*{Relation to prior work}
Litherland \cite[Theorem~1, p.~75]{Litherland1979} used signature jumps to show independence of positive torus knots. Hedden, Kirk and Livingston \cite[Theorems~1 and~2]{HKL2012} found a free abelian subgroup of infinite rank in the algebraic kernel on algebraic knots, and showed that a particular four-term combination has infinite order. Conway, Kim and Politarczyk \cite[Theorem~1.1 and Corollary~1.2]{CKP2023} proved topological independence for iterated torus knots with the same prime power winding at every stage, positive coefficients coprime to that winding, and last coefficient prime and coprime to the earlier ones. Hom and Park characterize ribbon sums of $\gamma_0$-sharp fibered knots \cite[Theorem~1.1 and Corollary~1.2]{HP2026a}. They also prove rigidity when the upper knot has winding $p>1$ and both knots are cables of the same companion \cite[Theorem~1.2]{HP2026b}.

Algebraic knots are the links of irreducible plane curve singularities and satisfy the strict growth condition of \cite[p.~1182]{HKL2012}. A preprint contributed by Renxun Huang on 22 December 2026 \cite[Theorem~1.1 and AI disclosure, pp.~1--2]{Huang2026} presents an argument for their independence in ordinary locally flat and smooth concordance by twisted Blanchfield pairings and Fourier analysis of signature jumps. Memarzanjany's separate Lean~4 release of 28 December 2026 concerns the smooth statement \cite{Memarzanjany2026}. We claim no priority for these statements.

Two related preprints by the present author treat signed sums of algebraic knots with unmarked open complements \cite[Theorems~1.3 and~1.4]{MemarzanjanyRational} and sums of nontrivial cables of fibered knots bounding locally flat disks in integral homology balls \cite[Theorem~1.1]{MemarzanjanyCables}. The second allows trivial companions and winding at least two, including $|b|=1$ when the resulting cable is nontrivial. Its algebraically slice blocks may have two equal signed products of absolute value two. For surviving pairs of roots here, the products have opposite signs and equal magnitudes. We then recover the companions recursively. We permit nested sums, both signs of $b$ and nonprimitive disk meridians, with graph knots as companions. The page and covering arguments share ideas with these preprints. The proof below uses neither of their conclusions.

Corollary~\ref{cor:miller} answers Miller's Problem~4.7 \cite[preprint, p.~11]{Miller2023} in the negative for every winding $a\ge 2$, even in rational concordance. Hedden \cite[proof of Corollary~1.5]{Hedden2008} used the two trefoils to disprove smooth additivity. Using Hom's cabling formula, Miller \cite[after Theorem~5.1]{Miller2023} tested any knot $K$ with Heegaard Floer invariant $\eps(K)=1$ against $-K$. Johanningsmeier, Kim, and Miller \cite[p.~94]{JKM2026} highlighted the open topological question. At the end of Section~\ref{sec:twist} (Proposition~\ref{prop:miller-direct}), we give a direct deduction from the signature calculation of non-additivity on $(T,-T)$ for every nontrivial torus knot $T$ and every $a\ge 2$, requiring only the depth-one equation $2/a=0$ and none of the general tree induction of Section~\ref{sec:recovery}.

\subsection*{Outline of the proof}
Section~\ref{sec:methods} documents the human and AI contributions. Section~\ref{sec:ribbon} constructs smooth ribbon concordances $K(\rho(\cF))\le K(\cF)$, proving $(2)\Rightarrow(3)\Rightarrow(1)$ of Theorem~\ref{thm:main} and deducing Corollaries~\ref{cor:ribbon-order}--\ref{cor:miller} from $(1)\Rightarrow(2)$. In Section~\ref{sec:pages}, we build an explicit surface bundle description of the zero surgery $M$ on $K(\cF)$ by gluing holed-disk sum pieces and cutoff cable shells across annular collars; a global phase flow acts periodically off the collars and shears each entry collar by $\delta_{\mathrm{entry}}=1/(ab)$ and each exit collar by $\delta_{\mathrm{exit}}=-a/b$. Every collar circle separates its page component, so these shears are invisible in $H_1(M)$ and on the ordinary homology of the page. In Section~\ref{sec:partition}, finite-cyclic Poincaré--Lefschetz duality on $X_n=Z/t^n$ over a prime field $k=\F_p$ ($p\equiv -1\pmod S$) produces a self-annihilating restriction subspace $P\subset H^1(L;k)$ whose diagonal stabilizer partitions the nonplanar nodes into blocks with even Frobenius spectral multiplicities. In Section~\ref{sec:labels}, we lift $Z$ to a finite class-two nilpotent $p$-group cover $W$ in which each collar circle acquires central holonomy $z_e=\kappa B_e/n_e$ proportional to the sum of symplectic bivectors below~$e$. Section~\ref{sec:sign} establishes a general four-dimensional equivariant signature bound for mapping tori of annular multitwists bounding free topological $\Z/p$-manifolds, capping the twists by explicit smooth $A_{N-1}$ Lefschetz models and stabilizing the free topological quotient before applying the smooth Atiyah--Singer $G$-signature formula. Applying this bound in Section~\ref{sec:twist} to cyclic quotients $V_q=W/\langle\vartheta^q\rangle$ as $q\to\infty$ yields trigonometric $\csc^2$ identities whose rational-function poles isolate each depth separately. Section~\ref{sec:recovery} inducts on the forest to force $\rho(\cF)=\varnothing$, and Section~\ref{sec:checks} records the formal verification and reproducibility boundary.

\section{Methodology}\label{sec:methods}

Fereydoun Memarzanjany directed the research, selected the questions about algebraic knots, cabling and satellites, and set the requirements for attribution and formal verification. The project records describe substantial use of AI for both the arguments and the text.

\subsection*{Roles of AI models and tools}
\begin{itemize}
\item OpenAI GPT-6.3 Astra developed the signature argument in dimension four for signed trees and worked on an earlier paper and its review. Anthropic Claude Opus~5.6 Max developed the forest argument with planar stages, the explicit local filling and the two-term torus test. A separate Opus reading suggested corrections to the geometry, averaging and handle count.
\item Astra sessions developed the Lean~4.34.1 work on forest recovery and the specific trefoil--cinquefoil obstruction. Opus~5.6 wrote auxiliary Lean and Python checks. These developments draw on Mathlib and adaptations of singular homology and duality from \emph{Quantum topology in Lean} (Anthropic and contributors, Apache-2.0). Earlier Google Gemini models assisted with library code. Their precise versions have not been confirmed.
\item Google Gemini~4 Carbon combined the previous drafts, expanded proofs, looked up references and prepared the initial correspondence with Lean. OpenAI GPT-6.3 Astra (maximum reasoning) reviewed the draft, sources and formal statements, reran tests and revised the order proof, filling and formal coverage. A fresh review with the same model corrected localization in Lemma~\ref{lem:finite}. Astra also checked Hedden's trefoil example.
\end{itemize}

\subsection*{Scope and limits of formal and computational evidence}
The proofs use no numerical approximation or finite search. Section~\ref{sec:checks} explains the private computational records and their limits. The four-dimensional argument and the general classification in Theorem~\ref{thm:main} are paper proofs. The formal result about nonadditivity concerns one pair at every winding and uses a two-dimensional trace.

\section{Ribbon concordance from the reduction}\label{sec:ribbon}

We first prove sufficiency in Theorem~\ref{thm:main} and show how Corollaries~\ref{cor:ribbon-order}--\ref{cor:miller} follow once $(1)\Rightarrow(2)$ of Theorem~\ref{thm:main} is established.

\begin{proposition}\label{prop:ribbon-reduction}
For every cable forest $\cF$, one has $K(\rho(\cF))\le K(\cF)$. In particular, if $\rho(\cF)$ is empty then $K(\cF)$ bounds a smooth ribbon disk in $B^4$, which in turn implies that $K(\cF)$ is rationally slice.
\end{proposition}
\begin{proof}
The relation $\le$ of Definition~\ref{def:rational-slice} is reflexive (by vertical cylinders, or radial extension of smooth ambient isotopies of $S^3$) and transitive (by stacking and rescaling $[0,2]\to[0,1]$). We check that $\le$ is preserved by connected sum, admits $U\le J\cs -J$ for every knot $J$, and is preserved by $C_{a,b}$.

\smallskip\noindent\emph{Connected sum.}
Suppose $K_0\le K_1$ via a smooth ribbon annulus $A\subset S^3\times[0,1]$, cylindrical on $[0,\delta]\cup[1-\delta,1]$, and let $L\subset S^3$ be any oriented knot. Choose a Riemannian metric on $A$ equal to the product metric near $\partial A$. Because $H|_A$ is Morse with only index-$0$ minima and index-$1$ saddles, the stable manifold of every saddle is one-dimensional; hence a generic point of $K_0\times\{0\}$ misses the stable manifolds of all saddles, and its ascending gradient trajectory $\gamma$ reaches $K_1\times\{1\}$ monotonically in height $u\in[0,1]$. Let $N_A(\gamma)\cong[-1,1]\times[0,1]$ be a thin level-preserving strip around $\gamma$ in $A$. By parametrized isotopy extension on the level spheres $S^3\times\{u\}$, we may ambient-isotope $A$ preserving $H$ so that $N_A(\gamma)$ becomes a standard vertical flat strip $I_0\times[0,1]$ inside an unknotted ball cylinder $B^3_0\times[0,1]$ meeting $A$ nowhere else. Choose a ball $B^3_1$ containing the knotted arc of $L$ left after removing a small ball about a standard short subarc, and identify its ends and collars with those of $I_0$ respecting orientation. Replacing $I_0\times[0,1]\subset B^3_0\times[0,1]$ by $(L\cap B^3_1)\times[0,1]$ splices in $L$ without adding any critical points of $H$, showing $K_0\cs L\le K_1\cs L$. Iterating gives $K_0\cs L_0\le K_1\cs L_1$ whenever $K_0\le K_1$ and $L_0\le L_1$.

\smallskip\noindent\emph{Pair cancellation $U\le J\cs -J$.}
Realize $J$ as the closure in $\R^3$ of a smooth properly embedded arc $\alpha\colon[-1,1]\hookrightarrow\R^2\times[0,\infty)$ with $[-1,1]\times\{(0,0)\}$, such that $\alpha(s)=(\pm 1,0,1-|s|)$ for $|s|\in[1-\delta,1]$ (meeting $\{x_3=0\}$ orthogonally along straight vertical segments) and $h(s)=x_3(\alpha(s))>0$ on $(-1,1)$. By first compressing the vertical scale away from the ends and then making a small $C^\infty$-perturbation on $[-1+\delta,1-\delta]$, assume $h$ is Morse on $(-1,1)$ with $\max h<1$ attained at a unique global maximum $s_*\in(-1,1)$. Adapting the reflection in the second proof of Fox and Milnor \cite[Lemma~3, pp.~263--264]{FM1966} to a smooth disk, spin $\alpha$ through a half-turn $\theta\in[0,\pi]$ into $\R^3\times[0,1)$:
\[
  \Delta=\big\{\big(\alpha_1(s),\alpha_2(s),h(s)\cos\theta,h(s)\sin\theta\big):s\in[-1,1],\ \theta\in[0,\pi]\big\}.
\]
Near $|s|=1$, $(h(s)\cos\theta,h(s)\sin\theta)$ are polar coordinates on a smooth upper half-disk orthogonal to $\{y_4=0\}$, so $\Delta$ is smooth up to its boundary at $y_4=0$. The boundary arcs at $\theta=0$ and $\theta=\pi$ lie in opposite half-spaces of $\R^3\times\{0\}$, related by reflection across $\{y_3=0\}$ and traversed in opposite directions, so after one-point compactifying $\R^3$ to $S^3$ away from a large ball containing $\Delta\cap\R^3$, $\partial\Delta\subset S^3\times\{1\}$ (setting $u=1-y_4$) is smoothly isotopic to $J\cs -J$. At any interior point $(s,\theta)\in(-1,1)\times(0,\pi)$, $\nabla u=(-h'(s)\sin\theta,-h(s)\cos\theta)$ vanishes if and only if $\theta=\pi/2$ and $h'(s)=0$, where the Hessian of $u=1-h(s)\sin\theta$ is $\operatorname{diag}(-h''(s),h(s))$. Since $h''(s)\ne 0$ and $h(s)>0$, every critical point of $u$ is nondegenerate of Morse index $0$ or $1$, and $(s_*,\pi/2)$ is the unique global minimum $u_{\min}=1-h(s_*)$. By the Morse lemma, for small $\eps>0$ the sublevel set $\{p\in\Delta:u(p)<u_{\min}+\eps\}$ is a smooth open disk whose boundary in $S^3\times\{u_{\min}+\eps\}$ is an unknot. Excising this sublevel disk, straightening short collars at both ends by isotopy extension applied to the nearby regular levels, and rescaling $[u_{\min}+\eps,1]\to[0,1]$ yields $U\le J\cs -J$.

\smallskip\noindent\emph{Cabling.}
Suppose $K_0\le K_1$ via $A\subset S^3\times[0,1]$, cylindrical on $[0,\delta]\cup[1-\delta,1]$. Orient the parameter annulus by the interval first. Choose an orientation-preserving diffeomorphism $\iota\colon S^1\times[0,1]\xrightarrow{\sim}A$ of the form $\iota(\zeta,t)=(k_0(\zeta),t)$ on $[0,\delta]$ and $\iota(\zeta,t)=(k_1(\zeta),t)$ on $[1-\delta,1]$, keeping the annulus parameter $t\in[0,1]$ distinct from the ambient height $H\colon S^3\times[0,1]\to[0,1]$. Let $\Psi\colon S^1\times[0,1]\times D^2\hookrightarrow S^3\times[0,1]$ be a smooth oriented tubular neighborhood of $A$ extending a zero-framed tube $(T_0(\zeta,w),t)$ of $K_0$ on $[0,\delta]$ and taking a level-product form $(T_1(\zeta,w),t)$ on $[1-\delta,1]$. The normal plane bundle is trivial since the annulus retracts to a circle, and a prescribed framing at one end extends for the same reason. For $0<r_0<1$ put $A'=\Psi(S^1\times[0,1]\times\{r_0\})$, with ends $K'_0,K'_1$. Cap $A$ by oppositely signed end Seifert surfaces, pushed slightly inside along the collars. This closed cycle pairs trivially with the relative class of $A'$ because $H_2(S^3\times[0,1];\Z)=0$. The annuli are disjoint, so the only intersections are the two signed linking numbers. Hence $\lk(K_1,K'_1)=\lk(K_0,K'_0)=0$, and $T_1$ is also zero-framed.

For $a\ge 2$, $\gcd(a,b)=1$, and $0<\eps<1$, define $f_\eps\colon S^1\times[0,1]\hookrightarrow S^3\times[0,1]$ by
\[
  f_\eps(z,t)=\Psi(z^a,t,\eps z^b).
\]
By Bézout's identity ($p_0 a+q_0 b=1\implies z=(z^a)^{p_0}(z^b)^{q_0}$), $(z,t)\mapsto(z^a,t,\eps z^b)$ is a smooth embedding into $S^1\times[0,1]\times D^2$. Its composite with $\Psi$ is equal to the vertical cylinder over $C_{a,b}(K_0)$ on $[0,\delta]$ and over $C_{a,b}(K_1)$ on $[1-\delta,1]$. As $\eps\to 0^+$, $h_\eps=H\circ f_\eps$ converges in $C^2(S^1\times[0,1],\R)$ to $h_0(z,t)=H(\iota(z^a,t))$, the pullback of $H|_A$ along the $a$-fold covering map $(z,t)\mapsto\iota(z^a,t)$. Because a covering map is a local diffeomorphism, $h_0$ is Morse on $S^1\times[0,1]$ with $\partial_t h_0\equiv 1$ on $[0,\delta]\cup[1-\delta,1]$ and only index-$0$ and index-$1$ critical points. By $C^2$-stability of Morse functions on the compact region $S^1\times[\delta,1-\delta]$, for sufficiently small $\eps>0$ the height $h_\eps$ is Morse with only minima and saddles, proving $C_{a,b}(K_0)\le C_{a,b}(K_1)$.

This also explains why cabling is well defined on all three concordance groups. For any smooth or locally flat concordance annulus, even in a rational homology cobordism, use a product collar and a normal disk bundle extending the end tubes \cite[Theorems~2.21 and~5.16]{FNOP2025}. We prescribe the two bundles first, trivialize from the lower end and apply the same intersection calculation over $\Q$. Thus the upper framing is zero as an integer. The cabled annulus inside this product bundle is locally flat, and smooth in the smooth case. This construction needs no critical-point restriction.

\smallskip\noindent\emph{Completion of $(2)\Rightarrow(3)\Rightarrow(1)$.}
Since $T_{a,\pm 1}$ is isotopic to $U$ and $T_{a,b}$ is isotopic to $T_{|b|,\sgn(b)a}$ for $|b|\ge 2$, each step of Definition~\ref{def:forest-reduction} (planar erasure over $\varnothing$, terminal parameter normalization, pair cancellation $U\le K(T)\cs K(-T)$, and cabling) satisfies $K(\rho(\cF))\le K(\cF)$ by induction on $\cF$. When $\rho(\cF)=\varnothing$, we have $U\le K(\cF)$ via an annulus $A\subset S^3\times[\tfrac{1}{2},1]$ starting from the standard round unknot $U=S^1\times\{0\}\subset S^3$. Embed $S^3\times[\tfrac{1}{2},1]$ radially into $B^4\subset\C^2$ via $(y,u)\mapsto uy$; on the bottom collar $U\times[\tfrac{1}{2},\tfrac{1}{2}+\delta]$, this image is the flat annulus $\{\tfrac{1}{2}\le|z_1|\le\tfrac{1}{2}+\delta\}\times\{0\}$, which glues $C^\infty$-identically across $|z_1|=\tfrac{1}{2}$ to the flat disk $D^2_{1/2}\times\{0\}$. On the resulting smooth disk $D\subset B^4$, $\|x\|^2|_D$ equals $|z_1|^2$ on $D^2_{1/2}\times\{0\}$ (a single nondegenerate minimum at the origin) and $u^2$ on $A$ (only minima and saddles since $u\ge\tfrac{1}{2}>0$), so $D$ is a smooth ribbon disk in $B^4$. Since every smooth disk is locally flat and $B^4$ is a rational homology four-ball, $(3)\Rightarrow(1)$ is immediate.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:ribbon-order}--\ref{cor:miller}]
First suppose that $K_0=K(\cF_0)$ and $K_1=K(\cF_1)$ are rationally concordant via $(W,A)$ with $\partial W\cong S^3_1\sqcup\ov{S^3_0}$. Choose a locally flat spanning arc $\gamma\subset A$ from $p_0\in K_0$ to $p_1\in K_1$. By \cite[Theorems~2.21, 5.5, and~5.16]{FNOP2025}, $A$ admits an orientable (hence trivial) normal disk bundle $A\times D^2\hookrightarrow W$ meeting $\partial W$ in disk bundles of $K_0$ and $K_1$. Inside $A\times D^2$, excise the interior of a strip neighborhood $U_\gamma=N_A(\gamma)\times D^2\cong\allowbreak[0,1]\times D^1\times D^2\cong\allowbreak[0,1]\times D^3$, leaving $B=W\setminus\operatorname{int}(U_\gamma)$ and $D=A\setminus\operatorname{int}(N_A(\gamma))$. Identifying $\ov{S^3_0}$ with positively oriented $S^3$ via the reflection $\sigma$ sends $\ov{K_0}$ to $-K_0$, and gluing across $[0,1]\times S^2$ along the two side arcs $[0,1]\times\partial D^1$ identifies $(\partial B,\partial D)$ (after flattening the two boundary corners in the collar) with $(S^3,K_1\cs -K_0)$. In the rational Mayer--Vietoris sequence for $W=B\cup_{[0,1]\times S^2}U_\gamma$, $U_\gamma$ is contractible, $[0,1]\times S^2\simeq S^2$, $H_*(W;\Q)\cong H_*(S^3;\Q)$, and the connecting map $\partial_*\colon H_3(W;\Q)\to H_2([0,1]\times S^2;\Q)$ sends the generator $[S^3_1]$ to the end sphere $[\{1\}\times S^2]$, hence is an isomorphism $\Q\xrightarrow{\sim}\Q$. Exactness yields $H_k(B;\Q)=0$ for all $k\ge 1$ and $H_0(B;\Q)\cong\Q$, so $K_1\cs -K_0=K(\cF_1\sqcup -\cF_0)$ is rationally slice.

By Theorem~\ref{thm:main}, $\rho(\cF_1\sqcup -\cF_0)=\varnothing$, whence $\rho(\cF_0)=\rho(\cF_1)$. Conversely, if $\rho(\cF_0)=\rho(\cF_1)=\cG$, Proposition~\ref{prop:ribbon-reduction} furnishes smooth ribbon concordances $K(\cG)\le K_0$ and $K(\cG)\le K_1$ in $S^3\times[0,1]$, so $K_0$ and $K_1$ are smoothly (hence rationally) concordant. For any graph knot $K'=K(\cF')$ in the same rational concordance class the first implication gives $\rho(\cF')=\cG$. Thus $K(\cG)\le K'$ for every such $K'$. If $K'$ is itself least, then also $K'\le K(\cG)$. Agol's antisymmetry theorem \cite[Theorem~1.1]{Agol2022} gives isotopy, which suffices also for oriented graph knots by reversibility. This proves Corollary~\ref{cor:ribbon-order}.

For Corollary~\ref{cor:group-basis}, every reduced single tree with positive root parameter $b>0$ appears on the displayed list (1)--(2) exactly once: terminals have $2\le a<b$, and non-terminals have nonempty reduced companion $\cG$, uniquely representing its nonzero class in $\mathcal{C}_\Q^{\mathrm{gr}}$ by Corollary~\ref{cor:ribbon-order}. Every reduced single tree with $b<0$ is the negation of a unique list element. Any collected $\Z$-linear combination of list elements, written by replacing negative coefficients $-m$ ($m>0$) with $m$ negated trees, is already a reduced forest because all companion trees are reduced and no generator occurs with both signs. Theorem~\ref{thm:main} implies that no nonempty reduced forest is rationally slice, so the list maps to a $\Z$-basis of $\mathcal{C}_\Q^{\mathrm{gr}}$ and both surjective maps $\mathcal{C}_{\mathrm{sm}}^{\mathrm{gr}}\to\mathcal{C}_{\mathrm{top}}^{\mathrm{gr}}\to\mathcal{C}_\Q^{\mathrm{gr}}$ are isomorphisms. An iterated torus knot is represented by a single linear chain of nodes; its reduction erases only initial unknot stages $|b|=1$ and normalizes the innermost nonplanar torus stage to $2\le a_1<|b_1|$. Two such chains have the same nonempty reduced chain if and only if they represent isotopic oriented knots, yielding linear independence when no $\{K,-K\}$ pair is included.

For Corollary~\ref{cor:miller}, write $nJ$ for $|n|$ copies of $J$ or $-J$ according to the sign of $n\ne0$. Now let $J=K(\cF_J)$ and $L=K(\cF_L)$ be nonslice graph knots, so $\rho(\cF_J)\ne\varnothing$ and $\rho(\cF_L)\ne\varnothing$ by Theorem~\ref{thm:main}. For $a\ge 2$, the forest for $C_{a,1}(J)\cs C_{a,1}(L)$ reduces to $(a,1)[\rho(\cF_J)]\sqcup(a,1)[\rho(\cF_L)]$, a sum of two positive basis elements (possibly equal), whereas $C_{a,1}(J\cs L)$ reduces either to $\varnothing$ (if $\rho(\cF_L)=-\rho(\cF_J)$) or to the single positive basis element $(a,1)[\rho(\cF_J\sqcup\cF_L)]$. Since a free abelian basis cannot equate two positive basis elements with zero or one basis element, Corollary~\ref{cor:ribbon-order} rules out rational concordance. Finally, since $\mathcal{C}_\Q^{\mathrm{gr}}$ is torsion-free and $\rho(\cF_J)\ne\varnothing$, the multiples $nJ$ ($n\in\Z\setminus\{0\}$) represent pairwise distinct nonzero classes, so the elements $C_{a,1}(nJ)$ ($a\ge 2$, $n\ne 0$) are distinct positive basis vectors in Item~(2) of Corollary~\ref{cor:group-basis}.
\end{proof}

\section{The pages of zero surgery}\label{sec:pages}

It remains to prove $(1)\Rightarrow(2)$ of Theorem~\ref{thm:main}. Given a cable forest $\cF$, define the \emph{depth} $d_v\ge 1$ of each node $v$ to be the product of the longitudinal windings $a_w$ over all strict ancestors $w$ of $v$ ($d_v=1$ at roots of $\cF$). Call a node $v$ \emph{planar} if $|b_v|=1$, and let $\cN$ be the set of nonplanar nodes ($|b_v|\ge 2$).

\subsection*{Pieces and zero-framed gluing}
We assemble the zero surgery $M$ on $K(\cF)$ from explicit fibered building blocks, inserting sum pieces even for zero or one summand:
\begin{enumerate}
\item \emph{Sum pieces.} For an $m$-fold sum ($m\ge 0$), let $\Sigma_m\subset\C$ be a closed disk $D^2_R$ with $m$ disjoint open subdisks removed. Take $\Sigma_m\times S^1$ with local phase $\theta\in\R/\Z$ on the $S^1$ factor, oriented as the product of the planar complex orientation of $\Sigma_m$ with $S^1$. On the outer circle and on each inner hole circle, let $x\in\R/\Z$ be the counterclockwise planar angle around that circle's center. Glue the exterior of the $j$-th summand along the $j$-th hole torus by matching $(x,\theta)$ with its zero-framed longitude and meridian. (When $m=0$, $\Sigma_0\times S^1=D^2_R\times S^1$ is the exterior of $U$; when $m\ge 2$, disjoint arcs in $\Sigma_m$ separating the holes with endpoints on $\partial D^2_R$ sweep out meridional annuli that cap to connected-sum splitting spheres in $S^3$ upon meridian Dehn filling, while in $H_1(\Sigma_m;\Z)$ the counterclockwise outer circle equals the sum of the counterclockwise hole circles.)
\item \emph{Cable shells.} For a node of parameters $(a,b)$ ($a\ge 2$, $\gcd(a,b)=1$), fix a smooth cutoff $\chi\colon[0,2]\to[0,1]$ equal to $1$ on $[0,3/2]$ and $0$ on $[7/4,2]$. On $S^1\times D^2_2$ with coordinates $(\zeta,w)$ (oriented by $\ang\zeta$, $|w|$, $\ang w$), set
\begin{equation}\label{eq:cable-poly}
  D(\zeta,w)=w^a-\chi(|w|)\zeta^b,\qquad R_u(\zeta,w)=\big(e(au)\zeta,e(bu)w\big).
\end{equation}
For all $u\in\R$ (and either sign of $b$), $|e(bu)w|=|w|$ gives $D\circ R_u=e(abu)D$. The zero locus $D^{-1}(0)$ lies in $\{|w|\le 1\}$ where $\chi\equiv 1$, hence coincides with the cable $\{(z^a,z^b):z\in S^1\}$. Fix Bézout integers $p_0,q_0\in\Z$ with $p_0 a+q_0 b=1$. On a thin neighborhood $\{|D|\le\eps\}$ ($0<\eps<1/4$, where $|w|>1/2$), define $z(\zeta,w)=\zeta^{p_0}(w/|w|)^{q_0}\in S^1$. Along $D=0$ we have $z(z_0^a,z_0^b)=z_0$ and $\partial D/\partial w=a z_0^{b(a-1)}\ne 0$ ($\C$-linear, hence orientation-preserving on the normal plane), so shrinking $\eps>0$ makes $(z,D)\colon\{|D|\le\eps\}\xrightarrow{\sim}S^1\times D^2_\eps$ an orientation-preserving tube chart satisfying exact equivariance
\[
  (z,D)\circ R_u=\big(e(u)z,\,e(abu)D\big).
\]
Set $N_{a,b}=\{(\zeta,w)\in S^1\times D^2_2:|D(\zeta,w)|\ge\eps\}$ with local phase $\ang D\colon N_{a,b}\to\R/\Z$. Near $|w|=2$, $\chi=0$ gives $D=w^a$ and $\ang D=a\ang w$. Glue the companion sum piece along $\{|w|=2\}$ by matching $(\ang\zeta,\ang w)$ with its outer $(x,\theta)$, and glue $N_{a,b}$ into its parent sum hole along $\{|D|=\eps\}$ by matching $(\ang z,\ang D)$ with $(x,\theta)$.
\end{enumerate}

At each stage of the recursion from leaves to root, multiplying the companion's unscaled local phase by $a$ matches $a\ang w=\ang D$ across $\{|w|=2\}$, yielding a circle map on the knot exterior that has degree $+1$ on an oriented meridian $\mu$. Because $H_1(E_K;\Z)=\Z\langle[\mu]\rangle$, the degree of this circle map on each oriented loop is its integer linking number with $K$; its constancy on $\{\ang D=\theta_0,|D|=\eps\}$ confirms inductively that $(\ang z,\ang D)$ realizes the true zero-framed longitude in $S^3$. Finally, cap the outer torus of the root sum piece by $D^2\times S^1$ (filling the outer longitude $x$ at each fixed $\theta$) to obtain the closed oriented zero-surgery three-manifold $M$. Define the global phase $\phi\colon M\to\R/\Z$ to be $d$ times the local phase on each piece, where $d=d_v$ on node $v$ and its parent sum piece, and $d=a_v d_v$ on its companion sum piece.

\subsection*{Collar flow and rational shears}
Insert smooth product collars $(\R/\Z)\times[0,1]\times(\R/\Z)$ with coordinates $(x,s,\theta)$ at every gluing torus: each cable node $v$ has an \emph{entry} collar from its parent sum piece to $\{|D|=\eps\}$ and an \emph{exit} collar from $\{|w|=2\}$ to its companion sum piece, with $s\in[0,1]$ always increasing \emph{towards the child} (into $N_v$ at entry, and out of $N_v$ into the companion sum piece at exit). Let $d_e$ be the depth of the adjacent sum piece ($d_e=d_v$ at entry, $d_e=a_v d_v$ at exit), so $\phi=d_e\theta$ on collar $e$. Let $\Phi_t\colon M\to M$ ($t\in\R$) be the smooth flow advancing $\phi$ by $+t$, defined by $\theta\mapsto\theta+t/d$ on a sum piece of depth $d$ (and on the outer $D^2\times S^1$ cap), by $R_{t/(dab)}$ on a cable shell $N_{a,b}$ of depth $d$, and on each collar $e$ by
\[
  \Phi_t(x,s,\theta)=\big(x+t g_e(s)/d_e,\ s,\ \theta+t/d_e\big),
\]
where $g_e\colon[0,1]\to\R$ is smooth and constant near $0$ and $1$. Matching the longitudinal speeds of $\theta\mapsto\theta+t/d$ and $R_{t/(dab)}$ at the collar endpoints (valid for both signs of $b$) fixes the endpoint values and net rational shear $\delta_e$:
\begin{equation}\label{eq:speeds}
\begin{array}{c|c|cc|c}
  \text{collar }e\text{ at }(a,b) & d_e & g_e(0) & g_e(1) & \delta_e=g_e(1)-g_e(0) \\ \hline
  \text{entry} & d & 0 & 1/(ab) & 1/(ab) \\
  \text{exit} & ad & a/b & 0 & -a/b
\end{array}
\end{equation}

Around an inner hole $\{|z-c_j|=r_j\}$ of $\Sigma_m$, moving towards the child decreases $\rho=|z-c_j|$ ($ds=-d\rho$), so $dx\wedge ds=d\rho\wedge dx>0$ agrees with the planar complex orientation of $\Sigma_m$; at entry to $N_{a,b}$, $s$ increases with $|D|$ and $(x,|D|,\ang D)$ is positive; at exit from $N_{a,b}$, $s$ increases with $|w|$ and $(\ang\zeta,|w|,\ang w)$ is positive (matching decreasing outer radius on the child $\Sigma_{m'}$). Consequently, $dx\wedge ds\wedge d\theta>0$ everywhere, and coorienting level pages of $\phi$ by $d\phi>0$ gives the positive page orientation $dx\wedge ds>0$ on \emph{every} collar. Write $\cN_e\subseteq\cN$ for the set of nonplanar nodes lying on the child side $s\ge 1$ of collar $e$ (containing $v$ itself at the entry of $v$ when $v\in\cN$, and only strict nonplanar descendants of $v$ at the exit of $v$). See Figure~\ref{fig:collar-tree}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92, every node/.style={font=\small}]
  % Parent sum piece
  \draw[thick, fill=gray!8] (-5.4,-1.0) rectangle (-3.6,1.0);
  \node[align=center] at (-4.5,0) {Parent\\$\Sigma_m$\\depth $d$};
  % Entry collar
  \draw[thick, fill=gray!18] (-3.6,-0.55) rectangle (-1.8,0.55);
  \draw[->, thick] (-3.3,-0.82) -- (-2.1,-0.82) node[midway, below] {$s:0\to 1$};
  \node[align=center] at (-2.7,0) {entry $e_{\mathrm{in}}$\\$\delta=\frac{1}{ab}$};
  % Cable shell
  \draw[thick, fill=gray!8] (-1.8,-1.15) rectangle (0.8,1.15);
  \node[align=center] at (-0.5,0) {Cable shell\\$N_{a,b}$\\$cd$ copies\\$S_{v,i}$};
  % Exit collar (a copies per shell page)
  \draw[thick, fill=gray!18] (0.8,0.35) rectangle (2.7,1.05);
  \draw[thick, fill=gray!18] (0.8,-1.05) rectangle (2.7,-0.35);
  \node at (1.75,0.08) {$\vdots$};
  \node[align=center] at (1.75,0.70) {exit $e_{\mathrm{out}}$};
  \node[align=center] at (1.75,-0.70) {$\delta=-\frac{a}{b}$};
  \draw[->, thick] (1.05,-1.32) -- (2.45,-1.32) node[midway, below] {$s:0\to 1$};
  % Child sum piece
  \draw[thick, fill=gray!8] (2.7,-1.15) rectangle (5.1,1.15);
  \node[align=center] at (3.9,0) {Companion\\$\Sigma_{m'}$ copies\\depth $ad$};
  % Brace for F_{e,i}
  \draw[decorate, decoration={brace, amplitude=5pt}, thick] (-1.8,1.35) -- (5.1,1.35)
    node[midway, above=5pt] {child subsurface $F_{e_{\mathrm{in}},i}$ ($\partial F_{e_{\mathrm{in}},i}$ oriented by $+x$ at $s=1$)};
\end{tikzpicture}
\caption{One stage, with $s$ increasing towards the child and $dx\wedge ds>0$. Each shell page has $a$ distinct exits. The right box groups all $cad$ companion pages. The brace marks the child side of one entry.}\label{fig:collar-tree}
\end{figure}

\begin{lemma}\label{lem:pages}
Fix an integer $c\ge 1$ and set $L=\phi^{-1}(\frac{1}{c}\Z/\Z)\subset M$, $\tau=\Phi_{-1/c}|_L$, $n_v=cd_v$, and $n_e=cd_e$.
\begin{enumerate}
\item Each collar $e$ meets $L$ in $n_e$ disjoint annuli $A_{e,i}\cong(\R/\Z)\times[0,1]$ cycled transitively by $\tau$. Whenever $n_e\mid m$, one has
\[
  \tau^m(x,s)=\big(x-m g_e(s)/n_e,\ s\big)
\]
on each $A_{e,i}$. If $c\mid m$ and $c d_v a_v |b_v|$ divides $m$ for every node $v$, then $\tau^m$ is the identity on $L$ outside the interiors of all collar annuli.
\item Each cable shell $N_v$ of parameters $(a,b)=(a_v,b_v)$ meets $L$ in $n_v$ connected compact surfaces $S_{v,i}$ cycled transitively by $\tau$. Capping every boundary circle of $S_{v,i}$ by a disk yields a closed connected oriented surface $\wh{S}_{v,i}$ of genus $(a-1)(|b|-1)/2$, on whose first homology $\tau^{n_v}$ acts with simple spectrum
\[
  \cT(a,b)=\big\{\lambda:\lambda^{a|b|}=1,\ \lambda^a\ne 1,\ \lambda^{|b|}\ne 1\big\}
\]
over any algebraically closed field of characteristic zero or coprime to $a|b|$.
\item Every annulus $A_{e,i}$ separates its connected component of $L$, cutting off on its child side $s\ge 1$ a connected compact surface $F_{e,i}$ whose unique boundary circle $\{s=1\}$ carries the induced boundary orientation $+x$. There is a natural $\tau$-equivariant orthogonal direct-sum decomposition for the algebraic intersection form on $L$,
\[
  H_1(L)=\bigoplus_{v\in\cN,\,i} H_1(\wh{S}_{v,i}),
\]
with any coefficient ring, and $H_1(F_{e,i})$ splits analogously over the capped pieces $\wh{S}_{v,j}$ belonging to $F_{e,i}$ (whose node set is $\cN_e$).
\end{enumerate}
\end{lemma}
\begin{proof}
Part~(1) follows immediately from the definition of $\Phi_t$: on a sum piece (or outer cap) of depth $d$, $\tau^m=\Phi_{-m/c}$ translates $\theta$ by $-m/(cd)$, which is the identity when $cd\mid m$, and on $N_v$ it acts by $R_{-m/(cd_v a_v b_v)}=\mathrm{id}$ when $c d_v a_v |b_v|\mid m$. The explicit condition $c\mid m$ also covers the empty forest, for which there are no shell divisibilities.

For Part~(2), $N_{a,b}$ is the complement of a codimension-two curve neighborhood in $S^1\times D^2_2$, hence connected. Since $R_u$ translates $\ang D$ by $abu$, $\ang D\colon N_{a,b}\to\R/\Z$ is a smooth fiber bundle; because a cable meridian maps to $1\in\pi_1(\R/\Z)=\Z$, the homotopy exact sequence shows that each single fiber $S_0=(\ang D)^{-1}(\theta_0)$ is connected. As $\phi|_{N_v}=d_v\ang D$, $N_v\cap L$ consists of $n_v=cd_v$ connected fibers $S_{v,i}$, cycled transitively by $\tau$, and $\sigma=\tau^{n_v}=\Phi_{-d_v}|_{S_{v,i}}=R_{-1/(ab)}$ acts by $(\zeta,w)\mapsto(e(-1/b)\zeta,e(-1/a)w)$ of exact order $h=a|b|$. At $\{|D|=\eps\}$, $S_{v,i}$ has one boundary circle rotated by $-1/(ab)$ (order $h$); at $\{|w|=2\}$, $a\ang w=\theta_0$ gives $a$ boundary circles cycled transitively by $\sigma$, with $\sigma^a(\zeta,w)=(e(-a/b)\zeta,w)$ rotating each circle of order $|b|$. Extending $\sigma$ radially across the $1+a$ boundary caps gives $\wh{S}_{v,i}$. On $S^1\times D^2_2$, the $S^1$-action $R_u$ has disk quotient $(S^1\times D^2_2)/S^1\cong D^2$, so deleting the invariant cable tube leaves an annulus $N_{a,b}/S^1\cong S_{v,i}/\langle\sigma\rangle$, and capping the two boundary orbits gives $\wh{S}_{v,i}/\langle\sigma\rangle\cong S^2$.

Besides the cable cap center (orbit size~$1$) and the $a$ companion cap centers (orbit size~$a$), a point $(\zeta,w)\in S_{v,i}$ is fixed by $\sigma^k$ ($1\le k<h$) only when $b\mid k$, and if $a\nmid k$ then $e(-k/a)\ne 1$ forces $w=0$. Along $w=0$, $D(\zeta,0)=-\zeta^b$ has $|D|=1>\eps$, and $\ang(-\zeta^b)=\theta_0$ has precisely $|b|$ solutions $\zeta\in S^1$, cycled transitively by $\sigma$ (orbit size~$|b|$). All remaining $\langle\sigma\rangle$-orbits on $\wh{S}_{v,i}$ are free of size~$h$. Lifting a cell decomposition of $S^2$ yields $\chi(\wh{S}_{v,i})=2h-(h-1)-(h-a)-(h-|b|)=1+a+|b|-h$, so $\wh{S}_{v,i}$ has genus $(h+1-a-|b|)/2=(a-1)(|b|-1)/2$ (a sphere when $|b|=1$). For $1\le k<h$, every fixed point of $\sigma^k$ is a nontrivial isolated rotation of local Lefschetz index $+1$, so the Lefschetz fixed-point formula gives $\operatorname{tr}(\sigma^k_*\mid H_1(\wh{S}_{v,i};\C))=2-\#\Fix(\sigma^k)=1-R^{(a)}(\sigma^k)-R^{(|b|)}(\sigma^k)$, where $R^{(j)}$ is the permutation character of a $j$-cycle ($R^{(j)}(\sigma^k)=j$ if $j\mid k$ and $0$ otherwise). Including $k=0$, the character of $\sigma_*$ on the free $\Z$-module $H_1(\wh{S}_{v,i};\Z)$ equals $R^{(1)}-R^{(a)}-R^{(|b|)}+R^{(h)}$, so its characteristic polynomial is
\[
  \frac{(t^h-1)(t-1)}{(t^a-1)(t^{|b|}-1)}\in\Z[t],
\]
whose roots are simple and equal $\cT(a,b)$ whenever $t^h-1$ is separable (characteristic $0$ or coprime to $h$).

For Part~(3), each root sum page (capped on the outside by $D^2$) is a sphere with one hole per root summand, each deeper sum page has one outer parent circle and one inner circle per summand, and each cable fiber $S_{v,i}$ has one parent circle and $a_v$ companion circles meeting distinct companion sum pages (as $\ang w$ shifts by $1/a_v$ between them). Thus the piece-incidence graph of $L$ is a disjoint union of $c$ finite trees rooted at the $c$ outer-capped initial sum pages. Every collar circle corresponds to a tree edge, hence separates its component of $L$ and cuts off a connected child subsurface $F_{e,i}$ on $s\ge 1$. Because $dx\wedge ds>0$ on $A_{e,i}$ and the outward normal of $F_{e,i}$ at $s=1$ is $-\partial_s$, contracting $\iota_{-\partial_s}(dx\wedge ds)=+dx$ gives the stated boundary orientation. Since each seam circle bounds a subsurface in $L$, capping all sum pages yields $2$-spheres ($H_1=0$) and capping planar cable shells ($|b|=1$) also yields $2$-spheres; Mayer--Vietoris across the separating collar circles gives the orthogonal direct-sum decompositions of $H_1(L)$ and $H_1(F_{e,i})$. Moreover, for a fixed collar $e$, the $n_e$ subsurfaces $F_{e,0},\dots,F_{e,n_e-1}$ partition all copies $S_{v,j}$ of nodes $v\in\cN_e$.
\end{proof}

\section{The disk exterior and a partition of the nodes}\label{sec:partition}

Assume now that $K(\cF)$ bounds a properly embedded locally flat disk $D$ in a compact connected oriented topological rational homology four-ball $B$ with $\partial B\cong S^3$. If $\cF=\varnothing$ then $\rho(\cF)=\varnothing$ immediately, so assume $\cF$ has at least one node. By Friedl, Nagel, Orson, and Powell \cite[Theorems~2.21 and~5.16]{FNOP2025}, a smooth normal bundle of $K(\cF)\subset S^3$ taken in product with a collar extends as a bundle, before choosing a global framing, to an oriented linear normal disk bundle $\ov{\nu}(D)\subset B$, which is globally trivial ($\ov{\nu}(D)\cong D\times D^2$) because $D$ is contractible. Let $X=B\setminus\operatorname{int}(\ov{\nu}(D))$ be the compact disk exterior. In the rational Mayer--Vietoris sequence for $B=X\cup_{D\times S^1}(D\times D^2)$, rational acyclicity of $B$ implies $H_*(X;\Q)\cong H_*(S^1;\Q)$ generated in degree~$1$ by an oriented meridian $\mu$. Any trivialization $D\times D^2\cong\ov{\nu}(D)$ restricts on $\partial D$ to a parallel $\gamma_D=\partial D\times\{w_0\}$ differing from the zero-framed longitude $\lambda_0$ of $K(\cF)$ by $m\mu$ for some $m\in\Z$. In $X$, $\gamma_D=\partial(D\times\{w_0\})$ is null-homologous, while $\lambda_0$ bounds a Seifert surface already in $E_{K(\cF)}\subset\partial X\subset X$; since $[\mu]\ne 0$ in $H_1(X;\Q)$, we have $m=0$. Thus the $\mathrm{SO}(2)$ framing difference along $\partial D$ has degree~$0$ and extends across $D$, matching the boundary trivialization identically and identifying $\partial X=M$ with matching orientation.

Let $\delta\colon\pi_1(X)\to H_1(X;\Z)/\text{torsion}\cong\Z$ be the free abelian quotient normalized by $c=\delta([\mu])>0$. On $M=\partial X$, $\delta$ restricts to $c\phi_*$, so using a boundary collar of $X$ we realize $\delta$ by a continuous map $h\colon X\to\R/\Z$ with $h|_M=c\phi$. Form the connected infinite cyclic cover
\[
  Z=\big\{(y,r)\in X\times\R:h(y)\equiv r\pmod 1\big\},\qquad t(y,r)=(y,r+1).
\]
In the notation of Lemma~\ref{lem:pages}, the flow trivialization $L\times\R\xrightarrow{\sim}\partial Z$, $(y,r)\mapsto(\Phi_{r/c}(y),r)$, identifies the deck generator $t$ on $\partial Z$ with
\begin{equation}\label{eq:return}
  t(y,r)=(\tau(y),r+1),
\end{equation}
retaining all $c$ pages of $L$ simultaneously when $c>1$.

Set $S=\operatorname{lcm}_v(c d_v a_v |b_v|)\ge 2$ and let $\cD=\{d_e:e\text{ a collar}\}$ be the finite set of collar depths. By \cite[Theorem~3.16(2)]{FNOP2025}, the compact topological four-manifold $X$ (with nonempty boundary $M$) admits a homotopy equivalence $f_X\colon K_X\xrightarrow{\simeq}X$ from a finite CW complex $K_X$. In particular, $H_*(X;\Z)$ is finitely generated and zero above degree~$4$, so its torsion in degrees $1$ through $4$ involves only finitely many primes. By Dirichlet's theorem on primes in arithmetic progressions, applied to the reduced residue class $-1$ modulo $S$, choose an odd prime $p$ satisfying
\begin{equation}\label{eq:prime}
  p\equiv -1\pmod S,\qquad p-1>2\sum_{d\in\cD}d,\qquad H_*(X;\F_p)\cong H_*(S^1;\F_p).
\end{equation}
Fix coefficients in the finite field $k=\F_p$ unless specified otherwise.

Pulling $Z\to X$ back along $f_X$ produces a $\Z$-equivariantly homotopy-equivalent cover $\wt{K}_X\to K_X$ whose cellular chain complex over $k$ is a bounded complex of finitely generated free modules over the principal ideal domain $k[t^{\pm 1}]$. Hence each $H_i(Z;k)$ is finitely generated over $k[t^{\pm 1}]$. In the long exact sequence associated to $0\to C_*(\wt{K}_X;k)\xrightarrow{t-1}C_*(\wt{K}_X;k)\to C_*(K_X;k)\to 0$, the map $H_1(X;k)\to H_0(Z;k)$ is surjective between one-dimensional $k$-spaces, hence bijective; exactness and $H_{\ge 2}(X;k)=0$ force $t-1\colon H_i(Z;k)\to H_i(Z;k)$ to be surjective (and hence bijective, by Noetherianity) for every $i\ge 1$. Consequently $H_i(Z;k)$ has no free $k[t^{\pm 1}]$-summand, so $H_*(Z;k)$ is finite-dimensional over $k$. Since $\partial Z\cong L\times\R\simeq L$ also has finite-dimensional $k$-homology, the exact sequence of the pair shows that $H_*(Z,\partial Z;k)$ is finite-dimensional over $k$ as well.

\begin{lemma}\label{lem:lag}
The restriction image $P=\im(H^1(Z;k)\to H^1(L;k))$ equals its own annihilator $P^\perp$ with respect to the cup-product pairing $\omega(u,v)=\langle u\smile v,[L]\rangle$.
\end{lemma}
\begin{proof}
Since the graded spaces $H^*(Z;k)$, $H^*(\partial Z;k)$, and $H^*(Z,\partial Z;k)$ are finite-dimensional vector spaces over the finite field $k$, there exists a positive multiple $n$ of $c$ such that $(t^n)^*=\mathrm{id}$ on all three graded spaces. Set $X_n=Z/t^n$, a compact connected oriented topological four-manifold whose boundary $\partial X_n$, obtained from $L\times\R$ by identifying $(y,r)$ with $(\tau^n(y),r+n)$, fibers smoothly over $\R/n\Z\cong S^1$ via $\pi_n(y,r)=r/n\bmod 1$ with fiber $L=\pi_n^{-1}(0)$. On singular cochains, write $\pi\colon Z\to X_n$ for the covering. The generator $\gamma=t^n$ acts freely on singular simplices of $Z$ (and of $\partial Z$), so cumulative summation along free $\langle\gamma\rangle$-orbits makes $\gamma^*-1$ surjective on $C^*(Z;k)$, $C^*(\partial Z;k)$, and $C^*(Z,\partial Z;k)$, with kernels the cochains downstairs. Since $\gamma^*-1=0$ on cohomology, the resulting long exact sequences break into natural short exact sequences
\[
  0\longrightarrow H^{j-1}(Z;k)\xrightarrow{\,\partial\,}H^j(X_n;k)\longrightarrow H^j(Z;k)\longrightarrow 0,
\]
and analogously for $\partial Z\to\partial X_n$ and $(Z,\partial Z)\to(X_n,\partial X_n)$. Choosing a $0$-cochain $\beta\in C^0(Z;k)$ with $(\gamma^*-1)\beta=1$ (for instance $\beta(y,r)=\lfloor r/n\rfloor\bmod p$ using the pullback coordinate on $Z$), $d\beta$ pulls back a $1$-cocycle representing $\epsilon=\partial(1)\in H^1(X_n;k)$, and the cup-product Leibniz rule $d(\beta\smile\pi^*c)=d\beta\smile\pi^*c$ on any cocycle $c$ downstairs shows that $\partial(\pi^*\hat{z})=\epsilon\smile\hat{z}=(-1)^{j-1}\hat{z}\smile\epsilon$. Moreover $\epsilon|_Z=[d\beta]=0$.

On $\partial X_n$, $\epsilon|_{\partial X_n}$ agrees up to a global sign $\pm 1$ with $\pi_n^*([S^1]^*)$, whose Poincaré dual in $H_2(\partial X_n;k)$ is the fundamental class of the fiber $L$ (with one uniform sign across all $c$ components of $L$, cooriented by $\pi_n$). Thus for any lifts $\hat{u},\hat{v}\in H^1(\partial X_n;k)$ of $u,v\in H^1(L;k)$,
\[
  \langle\hat{u}\smile\hat{v}\smile\epsilon|_{\partial X_n},[\partial X_n]\rangle=\pm\omega(u,v).
\]
If $u,v\in P$, choose lifts $\hat{u},\hat{v}$ that are restrictions of classes in $H^1(X_n;k)$ (using surjectivity of $H^1(X_n;k)\to H^1(Z;k)$); then $\hat{u}\smile\hat{v}\smile\epsilon|_{\partial X_n}$ extends to $H^3(X_n;k)$ and hence pairs to zero with $[\partial X_n]=0\in H_3(X_n;k)$, giving $P\subseteq P^\perp$.

Conversely, suppose $v\in P^\perp$ and choose a lift $\hat{v}\in H^1(\partial X_n;k)$. For every $\hat{x}\in H^1(X_n;k)$, we have $\hat{x}|_L\in P$, so $\langle\hat{x}|_{\partial X_n}\smile(\hat{v}\smile\epsilon|_{\partial X_n}),[\partial X_n]\rangle=\pm\omega(\hat{x}|_L,v)=0$. By Poincaré--Lefschetz duality on $(X_n,\partial X_n)$ over the field $k$ \cite[Theorem~3.43]{Hatcher2002}, the image of $H^2(X_n;k)\to H^2(\partial X_n;k)$ is the exact annihilator of $\im(H^1(X_n;k)\to H^1(\partial X_n;k))$, so $\hat{v}\smile\epsilon|_{\partial X_n}=q|_{\partial X_n}$ for some $q\in H^2(X_n;k)$. Since $\epsilon|_Z=0$, $(q|_Z)|_{\partial Z}=(q|_{\partial X_n})|_{\partial Z}=0$, so $q|_Z$ lifts to $H^2(Z,\partial Z;k)$; by surjectivity of $H^2(X_n,\partial X_n;k)\to H^2(Z,\partial Z;k)$, we may subtract the image of a relative class in $H^2(X_n,\partial X_n;k)$ from $q$ without altering $q|_{\partial X_n}$, arranging $q|_Z=0$. Exactness now yields $q=\partial u$ for some $u\in H^1(Z;k)$. Restricting to $\partial X_n$ gives $\partial_{\partial X_n}(u|_L)=(\partial u)|_{\partial X_n}=q|_{\partial X_n}=\hat{v}\smile\epsilon|_{\partial X_n}=-\partial_{\partial X_n}(v)$; injectivity of $\partial_{\partial X_n}$ gives $v=-u|_L\in P$.
\end{proof}

Set $A=H_1(Z;k)$, so $A^*=H^1(Z;k)$ by universal coefficients over the field $k$. For each nonplanar node $v\in\cN$, let $V_v=\bigoplus_{i=0}^{n_v-1}H^1(\wh{S}_{v,i};k)$. By Lemma~\ref{lem:pages}(3), $H^1(L;k)=\bigoplus_{v\in\cN}V_v$ orthogonally for $\omega=\bigoplus_{v\in\cN}\omega_v$. Under the isomorphism $\bigwedge^2 A\cong(\bigwedge^2(A^*))^*$, let $\eta_v\in\bigwedge^2 A$ denote the bivector corresponding to the alternating bilinear form on $A^*$ given by restricting from $Z$ to $L$, projecting to $V_v$, and pairing via $\omega_v$.

\begin{lemma}\label{lem:partition}
There exists a unique partition $\Pi$ of $\cN$ such that for all $x=(x_v)_{v\in\cN}\in k^{\cN}$,
\begin{equation}\label{eq:kernel}
  \sum_{v\in\cN}x_v\eta_v=0\quad\Longleftrightarrow\quad x\text{ is constant on each block of }\Pi.
\end{equation}
Furthermore, for every block $\beta\in\Pi$ and every complex root of unity $\lambda\in\C^\times$,
\begin{equation}\label{eq:parity}
  \#\big\{v\in\beta:\lambda^{d_v}\in\cT(a_v,b_v)\big\}\quad\text{is even}.
\end{equation}
\end{lemma}
\begin{proof}
If $\cN=\varnothing$, $\Pi=\varnothing$ satisfies both assertions vacuously; assume $\cN\ne\varnothing$. Let $x\in k^{\cN}$ act diagonally on $\bigoplus_{v\in\cN}V_v$ by scalar multiplication by $x_v$ on $V_v$. By definition of $\eta_v$, $\sum_v x_v\eta_v=0$ means $\omega(x u,w)=0$ for all $u,w\in P$, which by Lemma~\ref{lem:lag} ($P^\perp=P$) is equivalent to $x P\subseteq P$. The set $\mathcal{A}=\{x\in k^{\cN}:x P\subseteq P\}$ is a unital $k$-subalgebra of $k^{\cN}$. Partition $\cN$ into equivalence classes $\Pi$ by grouping nodes $v,v'$ whenever $x_v=x_{v'}$ for all $x\in\mathcal{A}$. For any two distinct blocks $\beta\ne\beta'$, some element of $\mathcal{A}$ takes distinct values on $\beta$ and $\beta'$, so affine rescaling produces $x_{\beta,\beta'}\in\mathcal{A}$ equal to $1$ on $\beta$ and $0$ on $\beta'$. The product $\prod_{\beta'\ne\beta}x_{\beta,\beta'}\in\mathcal{A}$ is the indicator $1_\beta$ of $\beta$, proving that $\mathcal{A}$ is the span of $\{1_\beta:\beta\in\Pi\}$ and establishing \eqref{eq:kernel}.

The space $P$ is $\tau^*$-invariant by naturality of restriction and \eqref{eq:return}. Since $1_\beta\in\mathcal{A}$ commutes with $\tau^*$ (as $\tau$ permutes the $n_v$ surfaces within each fixed node $v$), $P=\bigoplus_{\beta\in\Pi}P_\beta$ splits into $\tau^*$-invariant Lagrangian subspaces $P_\beta=P\cap V_\beta$ of $(V_\beta,\omega_\beta)$, where $V_\beta=\bigoplus_{v\in\beta}V_v$. Nondegeneracy of $\omega_\beta$ identifies $V_\beta/P_\beta\cong P_\beta^*$ with the inverse-transpose action $(\tau^*)^{-T}$, so for every $\alpha\in\ov{k}^\times$ the characteristic-polynomial multiplicity of $\alpha$ on $V_\beta\otimes_k\ov{k}$ is the sum of the multiplicities of $\alpha$ and $\alpha^{-1}$ on $P_\beta\otimes_k\ov{k}$. Ordering the $n_v$ summands $W_i=H^1(\wh{S}_{v,i};\ov{k})$ ($i\in\Z/n_v\Z$) so that $\tau^*\colon W_{i+1}\to W_i$, an eigenvector $w=(w_i)$ of $\tau^*$ with eigenvalue $\alpha$ is uniquely determined by $w_0\in\ker((\tau^*)^{n_v}-\alpha^{n_v}\mathrm{id}\mid W_0)$. By Lemma~\ref{lem:pages}(2), since $p\nmid S$ and $\cT(a_v,b_v)$ is closed under inversion, $(\tau^*)^{n_v}|_{W_0}$ is diagonalizable with simple spectrum $\cT(a_v,b_v)$, and since $p\nmid n_v$ each $\mu\in\cT(a_v,b_v)$ has $n_v$ distinct simple $n_v$-th roots in $\ov{k}^\times$. Thus $\tau^*|_{V_v\otimes_k\ov{k}}$ is diagonalizable, and $\alpha$ occurs on $V_v\otimes_k\ov{k}$ with multiplicity~$1$ if $\alpha^{cd_v}\in\cT(a_v,b_v)$ and $0$ otherwise. Every eigenvalue $\alpha$ satisfies $\alpha^S=1$, so $\alpha^p=\alpha^{-1}$ by $p\equiv -1\pmod S$ in \eqref{eq:prime}; since $P_\beta$ is defined over $\F_p$, Frobenius invariance gives $\operatorname{mult}_{P_\beta}(\alpha)=\operatorname{mult}_{P_\beta}(\alpha^p)=\operatorname{mult}_{P_\beta}(\alpha^{-1})$, making $\operatorname{mult}_{V_\beta}(\alpha)=2\operatorname{mult}_{P_\beta}(\alpha)$ even. If $\lambda\in\C^\times$ has multiplicative order not dividing $S/c$, then $\lambda^{d_v}\notin\cT(a_v,b_v)$ for every $v\in\beta$ and the count in \eqref{eq:parity} is zero; if $\ord(\lambda)\mid(S/c)$, choose $\wt{\lambda}\in\C^\times$ with $\wt{\lambda}^c=\lambda$ (so $\wt{\lambda}^S=1$) and transfer $\wt{\lambda}$ across the order-preserving group isomorphism $\mu_S(\C)\cong\mu_S(\ov{k})$ (valid because $p\nmid S$) to obtain an $\alpha\in\mu_S(\ov{k})$ matching membership in $\cT(a_v,b_v)$ for all $v\in\beta$.
\end{proof}

\section{Central holonomy in a class-two nilpotent cover}\label{sec:labels}

Let $T=t_*$ on the finite $\F_p$-vector space $A=H_1(Z;k)$, write its finite order in $\mathrm{GL}(A)$ as $p^r m_0$ with $p\nmid m_0$, and put $T'=T^{p^r}$ and $X'=Z/t^{p^r}$. Over $k=\F_p$, $t^{p^r}-1=(t-1)^{p^r}$ remains bijective on $H_i(Z;k)$ for all $i\ge 1$ and vanishes on $H_0(Z;k)\cong k$, so the covering homology sequence for $Z\to X'$ shows that $X'$ is again a $k$-homology circle; in particular $H_2(X';k)=0$. The exterior-square automorphism $U'=\bigwedge^2 T'$ on $\bigwedge^2 A$ has order $s\mid m_0$, hence coprime to $p$. Set
\[
  C=\ker(U'-1)\subseteq\bigwedge^2 A,\qquad E=\frac{1}{s}\sum_{j=0}^{s-1}(U')^j\colon\bigwedge^2 A\twoheadrightarrow C,
\]
so $E^2=E$ and $E U'=U' E=E$. Because $p$ is odd, $\tfrac{1}{2}\in k$ exists, and $G=A\times C$ becomes a finite $p$-group of nilpotency class at most two under the multiplication
\[
  (x,u)(y,w)=\big(x+y,\ u+w+\tfrac{1}{2}E(x\wedge y)\big),
\]
with identity $(0,0)$, inverse $(-x,-u)$, and commutator $[(x,u),(y,w)]=(0,E(x\wedge y))$. Since $E(T'x\wedge T'y)=E(U'(x\wedge y))=E(x\wedge y)$, the map $(x,u)\mapsto(T'x,u)$ is an automorphism of $G$ fixing $C$ pointwise. Form the semidirect product $\wh{G}=G\rtimes\langle\hat{t}\rangle$ in which $\hat{t}(x,u)\hat{t}^{-1}=(T'x,u)$; then $C=\{0\}\times C$ is central in $\wh{G}$.

On $\pi_1(X')$, the height homomorphism to $p^r\Z\cong\Z$ splits by choosing a loop of height $p^r$; under path concatenation, conjugation by this loop induces $T'=t_*^{p^r}$ on $A=H_1(Z;k)$, so reducing $\pi_1(Z)$ to $A$ yields a surjective homomorphism $\rho_0\colon\pi_1(X')\twoheadrightarrow A\rtimes_{T'}\Z$. Pulling back the central extension $1\to C\to\wh{G}\to A\rtimes_{T'}\Z\to 1$ along $\rho_0$ gives a cohomology class in
\[
  H^2(\pi_1(X');C)\lhook\joinrel\longrightarrow H^2(X';C)\cong\operatorname{Hom}_k(H_2(X';k),C)=0,
\]
where injectivity holds by attaching cells of dimension at least three to the $p^r$-fold finite CW cover $K_{X'}\simeq X'$ to build a $K(\pi_1(X'),1)$ sharing its $2$-skeleton. Thus $\rho_0$ lifts to a homomorphism $\wt{\rho}\colon\pi_1(X')\to\wh{G}$. Because simple wedges span $\bigwedge^2 A$ and $E$ is onto, commutators of elements in $\im(\wt{\rho})$ above $A$ generate $\{0\}\times C$, forcing $\wt{\rho}$ to be surjective.

Let $W\to X'$ be the connected regular $\wh{G}$-cover classified by $\ker(\wt{\rho})$; then $W\to Z$ is a regular $G$-cover. Write $Y\subset\partial W$ for the preimage of $L\times\{0\}\subset\partial Z$. Lifting the flow coordinate of \eqref{eq:return} identifies $\partial W=Y\times\R$, where $Y$ is a closed (possibly disconnected) oriented surface on which $G$ acts freely in the first factor and $\hat{t}$ acts by an orientation-preserving diffeomorphism of $Y$ together with a constant translation of $\R$.

\begin{lemma}\label{lem:label}
For each collar $e$, set $B_e=\sum_{v\in\cN_e}\eta_v\in\bigwedge^2 A$. Then $B_e\in C$, and the holonomy in $G$ of the core of each annulus $A_{e,i}$ oriented by $+x$ is the same central element
\begin{equation}\label{eq:holonomy}
  z_e=\kappa B_e/n_e\in C,
\end{equation}
with a single uniform sign $\kappa\in\{1,-1\}$ across all collars $e$ and all $0\le i<n_e$.
\end{lemma}
\begin{proof}
For any compact connected oriented surface $F$ with at most one boundary circle and any linear map $\iota_F\colon H_1(F;k)\to A$, let $\Omega_F\in\bigwedge^2 A$ denote $(\bigwedge^2\iota_F)(\sum_{r=1}^g a_r\wedge b_r)$ for a positive symplectic basis $a_1,b_1,\dots,a_g,b_g$ of $H_1(\wh{F};k)$ (identifying $H_1(F;k)\xrightarrow{\sim}H_1(\wh{F};k)$ when $\partial F\cong S^1$). Up to a single convention sign determined by the orientation of $L$, $\Omega_F$ represents the cup pairing of $\wh{F}$ pulled back to $A^*$ via $\iota_F^*$. Take $\iota_{F_{e,i}}\colon H_1(F_{e,i};k)\to A$ induced by $F_{e,i}\subset L\times\{0\}\subset Z$. For each piece $S_{v,j}\subset L$, every boundary circle separates $L$ by Lemma~\ref{lem:pages}(3) and hence dies in $H_1(L;k)\to A$, so $H_1(S_{v,j};k)\to A$ factors uniquely through a linear map $\iota_{\wh{S}_{v,j}}\colon H_1(\wh{S}_{v,j};k)\to A$ without requiring a geometric map $\wh{S}_{v,j}\to Z$.

By the orthogonal splitting of Lemma~\ref{lem:pages}(3), $\Omega_{F_{e,i}}$ equals the sum of $\Omega_{\wh{S}_{v,j}}$ over the constituent pieces $S_{v,j}\subset F_{e,i}$, and summing over $0\le i<n_e$ exhausts all copies of $v\in\cN_e$ once each, giving $\sum_{i=0}^{n_e-1}\Omega_{F_{e,i}}=\pm B_e$. By \eqref{eq:return}, $\bigwedge^2 T$ cycles the $n_e$ terms $\Omega_{F_{e,0}},\dots,\Omega_{F_{e,n_e-1}}$ in a single orbit, so their sum $\pm B_e$ is fixed by $\bigwedge^2 T$ and a fortiori by $U'=(\bigwedge^2 T)^{p^r}$, placing $B_e\in C$. Since $n_e\mid S$ and $p\nmid S$, $\gcd(p^r,n_e)=1$, so $U'$ still cycles the $n_e$ terms $\Omega_{F_{e,i}}$ transitively; because $E$ averages along $U'$-orbits and fixes $C$, we obtain $E(\Omega_{F_{e,i}})=\frac{1}{n_e}E(\sum_{j=0}^{n_e-1}\Omega_{F_{e,j}})=\pm B_e/n_e$ for every $i$. In $\pi_1(F_{e,i})$, cutting $F_{e,i}$ into a standard polygon represents its outward-oriented boundary circle $\partial F_{e,i}$ as a product of handle commutators $\prod_{r=1}^g[\beta_r,\alpha_r]$; mapping into $G$ evaluates this commutator product to $(0,\pm E(\Omega_{F_{e,i}}))$, independent of basing paths in $Z$ because $C$ is central in $\wh{G}$. Since $\partial F_{e,i}$ is uniformly oriented by $+x$ at $s=1$ for every collar (Lemma~\ref{lem:pages}(3)), the resulting sign $\kappa\in\{1,-1\}$ is uniform across all $e$ and $i$.
\end{proof}

\begin{lemma}\label{lem:finite}
The rational homology $H_*(W;\Q)$ is finite-dimensional over $\Q$.
\end{lemma}
\begin{proof}
Because $G$ is a finite $p$-group and $\operatorname{char}(k)=p$, the regular $k[G]$-module admits a finite filtration whose successive quotients are trivial one-dimensional $G$-modules (by induction on $\dim_k M$, as any nonzero $k[G]$-module has nonzero $G$-fixed subspace). Inducting over the resulting short exact coefficient sequences on $Z$ shows that $H_*(W;k)\cong H_*(Z;k[G])$ is finite-dimensional over $k$. Now $W/\langle\hat{t}\rangle$ is a finite cover of $X'$ of degree $|G|$ (each coset of $\langle\hat{t}\rangle$ has a unique representative in $G$, and normality is unnecessary), so pulling back along the finite CW homotopy equivalence $K_{X'}\xrightarrow{\simeq}X'$ gives a connected finite CW complex $K_{W/\langle\hat{t}\rangle}\simeq W/\langle\hat{t}\rangle$ whose $\langle\hat{t}\rangle$-cover $\wt{K}_W\simeq W$ has a bounded cellular chain complex $C_*$ of finite free modules over $R=\Z[\hat{t}^{\pm 1}]$. Since $\dim_k H_*(C_*\otimes_\Z k)<\infty$ in every degree $j\ge 0$ (including $H_0(W;k)\cong k$, which is torsion over $k[\hat{t}^{\pm 1}]$ annihilated by $\hat{t}-1$), localization from the principal ideal domain $k[\hat{t}^{\pm 1}]$ to its fraction field $k(\hat{t})$ kills all finite-dimensional torsion, so $C_*\otimes_R k(\hat{t})$ is acyclic in every degree $j\ge 0$. Because reduction modulo~$p$ cannot increase determinant-minor ranks, $\operatorname{rk}_{\Q(\hat{t})}(\partial_{j+1})\ge\operatorname{rk}_{k(\hat{t})}(\partial_{j+1})$ for every boundary matrix, while $\partial_j\circ\partial_{j+1}=0$ enforces $\operatorname{rk}_{\Q(\hat{t})}(\partial_{j+1})+\operatorname{rk}_{\Q(\hat{t})}(\partial_j)\le\operatorname{rk}_R(C_j)=\operatorname{rk}_{k(\hat{t})}(\partial_{j+1})+\operatorname{rk}_{k(\hat{t})}(\partial_j)$. Hence equality holds in every degree, $C_*\otimes_R\Q(\hat{t})$ is acyclic, and $H_*(W;\Q)\cong H_*(C_*\otimes_\Z\Q)$ is a finitely generated torsion $\Q[\hat{t}^{\pm 1}]$-module, hence finite-dimensional over $\Q$.
\end{proof}

\section{An equivariant signature bound for annular twists}\label{sec:sign}

For an orientation-preserving diffeomorphism $\varphi\colon Y\to Y$ of a closed oriented surface $Y$, form the mapping torus $M_\varphi=(Y\times[0,1])/(y,1)\sim(\varphi(y),0)$, oriented by $\Omega_Y\wedge d\tau$ ($\tau\in[0,1]$). For a compact oriented four-manifold $V$ carrying an orientation-preserving action of a finite group $H$ and $g\in H$, write $\Sign(g,V)$ for the trace of $g_*$ on $H^+(V)$ minus the trace of $g_*$ on $H^-(V)$ for an $H$-invariant orthogonal splitting $H_2(V;\R)/\rad=H^+(V)\oplus H^-(V)$ of the real intersection form modulo its radical.

\begin{lemma}\label{lem:sign}
Let $H$ be a cyclic group of odd prime order acting freely and smoothly by orientation-preserving diffeomorphisms on a nonempty closed (possibly disconnected) oriented surface $Y$, permuting disjoint embedded annuli $A_1,\dots,A_J\subset Y$ via translations in positively oriented coordinates $(x,s)\in(\R/\Z)\times[0,1]$. Let $\varphi\colon Y\to Y$ be a smooth diffeomorphism commuting with $H$, equal to the identity outside $\bigcup_{j=1}^J A_j$, and given on $A_j$ by
\[
  \varphi(x,s)=\big(x+K_j f_j(s),\ s\big),
\]
where $K_j\in\Z$ and $f_j\colon[0,1]\to\R$ is smooth, $0$ near $0$, and $1$ near $1$. Suppose $M_\varphi$ bounds, up to orientation, a compact connected oriented topological four-manifold $V$ carrying a free orientation-preserving topological $H$-action extending the product $H$-action under the given equivariant boundary identification. For $1\ne g\in H$, let $\theta_j(g)\in(\R/\Z)\setminus\{0\}$ denote the translation in turns of $g$ on each annulus $A_j$ with $g(A_j)=A_j$. Then
\begin{equation}\label{eq:bound}
  \left|\sum_{j:\,g(A_j)=A_j}K_j\csc^2\big(\pi\theta_j(g)\big)\right|\le b_2(V)+b_0(Y)+3J.
\end{equation}
\end{lemma}
\begin{proof}
Omit any annulus with $K_j=0$ (leaving it inside the untwisted complement), since this neither changes $\varphi$ nor increases the right-hand side of \eqref{eq:bound}. If $h\in H$ maps $A_j$ to $A_k$ by $(x,s)\mapsto(x+c_{k,j}(h),s)$, commutation $h\circ\varphi=\varphi\circ h$ gives $K_j f_j(s)\equiv K_k f_k(s)\pmod 1$ for all $s\in[0,1]$; since $K_j f_j-K_k f_k$ is continuous and vanishes at $s=0$, we have $K_j f_j(s)=K_k f_k(s)$ on $[0,1]$, so $K_j=K_k$ and $f_j=f_k$ are constant along each $H$-orbit of kept annuli.

\smallskip\noindent\emph{Step 1: Equivariant Lefschetz filling of a twist.}
For $N\ge 1$, fix $0<r_1<\dots<r_N<1$, set $q(w)=\prod_{i=1}^N(w-r_i)$, and consider
\[
  \cX_N=\big\{(u,v,w)\in\C^2\times D^2:uv=q(w),\ |\nu|\le 1\big\},\qquad \nu=|u|^2-|v|^2.
\]
Because the roots of $q$ are simple, $\{uv=q(w)\}$ is a smooth complex surface in $\C^2\times D^2$, truncated smoothly along $|\nu|=1$ with corners at $|\nu|=|w|=1$, carrying the circle action $(u,v,w)\mapsto(e(c)u,e(-c)v,w)$. Away from the $N$ fixed points $(0,0,r_i)$, real hyperbolic scaling $(u,v)\mapsto(tu,v/t)$ ($t>0$) varies $\nu$ strictly monotonically. For fixed $(\nu,w)$ the two squared moduli are determined by their difference and their product $|q(w)|^2$. Off the fixed points at least one is positive, and the phase of that coordinate trivializes the circle orbit locally. Thus $(\nu,w)\colon\cX_N\to[-1,1]\times D^2$ is a principal $S^1$-bundle off $\{(0,r_i)\}$. Near $|w|=1$, $q(w)\ne 0$ makes $(u,w)$ holomorphic coordinates; writing $u=\rho_u e(x_-)$ and $\sigma=(1-\nu)/2\in[0,1]$, we have $\partial\sigma/\partial\rho_u=-(\rho_u+|q(w)|^2\rho_u^{-3})<0$, so on each fiber of $w$ we have $d(\operatorname{Re} u)\wedge d(\operatorname{Im} u)=2\pi\rho_u\,d\rho_u\wedge dx_-\propto +dx_-\wedge d\sigma$. Thus in the complex orientation of $\cX_N$, the outward-normal-first boundary orientation over $\partial D^2=\{w=e(\tau)\}$ is $+(dx_-\wedge d\sigma)\wedge d\tau$.

Along $\sigma=0$ ($\nu=1$, where $|u|\ge 1$ over all of $D^2$) and $\sigma=1$ ($\nu=-1$, where $|v|\ge 1$ over all of $D^2$), the $S^1$-equivariant circle coordinates $x_-=\ang u$ and $x_+=-\ang v$ satisfy $x_+-x_-=-\ang q(e(\tau))$ over $w=e(\tau)$. Choose a smooth lift $\alpha\colon[0,1]\to\R$ of $\ang q(e(\tau))$; since $q$ has $N$ simple zeros inside $\operatorname{int} D^2$, $\alpha(1)-\alpha(0)=N$, so $\alpha(\tau)-N\tau$ is $1$-periodic. On the mapping torus of $\varphi|_{A_j}$ for $K_j=N>0$, $\hat{x}=x+\tau N f_j(s)\bmod 1$ is a well-defined global circle coordinate restricting to $x$ near $s=0$ and $x+\tau N$ near $s=1$; thus the map sending $(x_-,\sigma,\tau)$ to $(\hat{x},s,\tau)=\big(x_--f_j(\sigma)(\alpha(\tau)-N\tau),\,\allowbreak\sigma,\,\allowbreak\tau\big)$ is an orientation-preserving $S^1$-equivariant diffeomorphism from $\cX_N|_{\partial D^2}$ onto the mapping torus of $\varphi|_{A_j}$ matching $x_-$ with $x$ near $s=0$ and $x_+$ with $x$ near $s=1$. When $K_j=-N<0$, use the model $\ov{\cX}_N=\{uv=q(\ov{w}),|\nu|\le 1\}$; orient this model by the negative of the orientation pulled back from $\cX_N$ under $(u,v,w)\mapsto(u,v,\ov{w})$. The reversal compensates for conjugation on the base. We retain the $S^1$-action and outward boundary orientation $+(dx_-\wedge d\sigma)\wedge d\tau$ and use the preceding formula with $\alpha$ a lift of $\ang q(e(-\tau))$ and with $N$ in that formula replaced by $K_j=-N$, the degree of this lift over the interval.

Attach the corresponding signed model $\cX^{(j)}$ for each kept annulus $A_j$ along its side solid tori $\{\sigma=0\}\cong S^1_{x_-}\times D^2$ and $\{\sigma=1\}\cong S^1_{x_+}\times D^2$ to $(Y\setminus\bigcup_j\operatorname{int} A_j)\times D^2$, and round corners along $\partial A_j\times\partial D^2$ to form a compact smooth oriented four-manifold $\cP$ with $\partial\cP=M_\varphi$. Each component has boundary, since every point of a model or of the product piece can be joined to the outer boundary. Use product collars of the side tori in the indicated phase coordinates. Using identical models and gluing maps on each $H$-orbit and defining $h\colon\cX^{(j)}\to\cX^{(k)}$ by $(u,v,w)\mapsto(e(c_{k,j}(h))u,e(-c_{k,j}(h))v,w)$ (which composes strictly by the translation cocycle $c_{l,k}(h_2)+c_{k,j}(h_1)\equiv c_{l,j}(h_2 h_1)\pmod 1$), we obtain a smooth orientation-preserving $H$-action on $\cP$ extending that on $M_\varphi$. Because $H$ acts freely on $Y$, any $1\ne g\in H$ acts freely on $(Y\setminus\bigcup_j\operatorname{int} A_j)\times D^2$, maps unpreserved models to disjoint models, and on each preserved model ($g(A_j)=A_j$, $\theta_j(g)\not\equiv 0\bmod 1$) fixes precisely the $|K_j|$ interior points $(0,0,r_1),\dots,(0,0,r_{|K_j|})$.

\smallskip\noindent\emph{Step 2: Intersection signature of $\cP$.}
On $\cX_N$, projection to $w$ over $|w|\le r_1/2$ is the trivial annulus bundle, with fiber coordinates $(x_-,\sigma)$. This initial sublevel set retracts to a circle. Only on the region $|w|\ge r_1/2$ do we use $|w|^2$ as a Morse function. At a side $|\nu|=1$ the coordinate $w$ is free, so the restriction there has no critical point in the region. In the interior the projection is a submersion except at the $N$ points $(0,0,r_i)$, where $w-r_i=q'(r_i)^{-1}uv+\dots$ gives $|w|^2=r_i^2+2r_i q'(r_i)^{-1}\operatorname{Re}(uv)+\dots$, a nondegenerate Morse critical point of index~$2$ by the two positive and two negative real directions of $\operatorname{Re}(uv)$. The Morse handle theorem, with a gradient-like field tangent to the sides, attaches one two-handle at each critical level. This gives exact handle homology $0\to H_2(\cX_N;\Z)\to\Z^N\xrightarrow{\partial}\Z$, where the first attaching circle generates $H_1(S^1;\Z)=\Z$. Indeed the circles $|u|=|v|$ over the real segment $[r_1/2,r_1)$ collapse at the first node, forming a thimble. Near the node it is the negative real plane $v=(-1)^N\ov u$ in the $(u,v)$ chart, and at $w=r_1/2$ its $x_-$-coordinate winds once. Thus $b_2(\cX_N)=N-1$. For $N\ge 2$ and $1\le i\le N-1$, let $\eps_i=(-1)^{N-i}$ so that $\eps_i q(w)\ge 0$ on $[r_i,r_{i+1}]$ with simple zeros at the endpoints; then the locus $S_i=\{(u,\eps_i\ov{u},w):w\in[r_i,r_{i+1}],\ |u|^2=\eps_i q(w)\}\subset\cX_N$ is a smooth two-sphere with pole tangent planes $\{(u,\eps_i\ov{u},0)\}$. Each tangent plane is totally real since both it and its complex multiple lie respectively in the real subspace $v=\eps_i\ov u$, $w\in\R$ and its complex multiple, which intersect only at zero. Multiplication by $\sqrt{-1}$ maps $T S_i$ transversely onto a normal complement with reversed orientation (via the transposition of the middle two vectors in $(e_1,\sqrt{-1}e_1,\allowbreak e_2,\sqrt{-1}e_2)$), so $S_i\cdot S_i=-\chi(S^2)=-2$. Since $\eps_{i+1}=-\eps_i$, $S_i$ and $S_{i+1}$ meet transversely once at $(0,0,r_{i+1})$, while non-adjacent spheres are disjoint. Suitably oriented, $[S_1],\dots,[S_{N-1}]$ realize the negative definite Cartan matrix $-A_{N-1}$ of rank $N-1=b_2(\cX_N)$, hence span $H_2(\cX_N;\R)$, and the connected group $S^1$ acts trivially on $H_2(\cX_N;\R)$. Reversing orientation on $\ov{\cX}_N$ ($K_j<0$) gives $+A_{N-1}$ of signature $+(N-1)$, so each preserved model contributes $-(K_j-\sgn K_j)$ to $\Sign(g,\cP)$.

Let $Y_0=Y\setminus\bigcup_j\operatorname{int} A_j$ and $U_{\mathrm{glue}}=\partial Y_0\times D^2$ (at most $2J$ solid tori). The sphere representatives remain in disjoint model interiors and keep their nonsingular intersection matrices in $\cP$. Because the direct sum $W_\cX$ of the model homologies injects as a nondegenerate $H$-invariant subspace of $H_2(\cP;\R)$, we have an $H$-invariant orthogonal splitting $H_2(\cP;\R)/\rad=W_\cX\oplus(W_\cX^\perp/\rad)$, while Mayer--Vietoris for $\cP=(Y_0\times D^2)\cup_{U_{\mathrm{glue}}}\bigsqcup_j\cX^{(j)}$ gives $\dim W_\cX^\perp\le b_2(Y_0)+b_1(U_{\mathrm{glue}})\le b_0(Y)+2J$ (as only closed components of $Y_0$ contribute to $b_2(Y_0)$). Permuted models in $W_\cX$ have zero trace at $g\ne 1$, yielding
\[
  \Sign(g,\cP)=-\sum_{j:\,g(A_j)=A_j}(K_j-\sgn K_j)+R,\qquad |R|\le b_0(Y)+2J.
\]

\smallskip\noindent\emph{Step 3: Stable smoothing of $V/H$ and fixed-point evaluation.}
Reversing the orientation of $V$ if $\partial V=\ov{M_\varphi}$ (which leaves $b_2(V)$ unchanged), assume $\partial V=M_\varphi$. Since $V$ is compact, connected, and oriented and $H$ acts freely, $V/H$ is a compact connected oriented topological four-manifold with boundary $M_\varphi/H$. By stable smoothing \cite[Theorem~9.9, first assertion]{FNOP2025}, there exists a closed oriented simply connected four-manifold $N_0$ such that the interior connected sum $(V/H)\cs N_0$ admits a smooth structure. The summand need not be smooth, and no vanishing of the Kirby--Siebenmann invariant is assumed. Because $\pi_1(N_0)=\{1\}$, the classifying homomorphism $\pi_1(V/H)\to H$ extends trivially across $N_0$, pulling back a smooth free $H$-manifold $\wt{V}\cong V\cs_{h\in H}N_0$ in which the $|H|$ copies of $H_2(N_0;\R)$ are permuted freely by $H$ and contribute zero trace at $g\ne 1$, so $\Sign(g,\wt{V})=\Sign(g,V)$. The resulting smooth boundary and $M_\varphi/H$ are homeomorphic closed three-manifolds. Each pair of corresponding components admits a diffeomorphism by uniqueness of smoothing in dimension three \cite[preprint, Section~2, p.~20]{AFW}. Composing the given boundary homeomorphism with its inverse diffeomorphism reduces the problem to a self-homeomorphism. The inclusion of diffeomorphisms into homeomorphisms is surjective on path components \cite[Appendix, p.~605, (3) and the following paragraph]{Hat1983}. Thus we can isotope the given identification downstairs to a diffeomorphism. Lift the isotopy starting at the given equivariant identification upstairs. Uniqueness of lifts preserves equivariance, and lifting the inverse isotopy gives an inverse. The final lift is smooth in covering charts. Using invariant smooth collars, glue $\wt V$ to $\ov{\cP}$ by this lift. The result $\mathcal Z$ is a closed connected smooth oriented four-manifold with smooth orientation-preserving $H$-action. Connectivity follows from the connected covering $\wt V$ and the fact that each component of $\cP$ meets the gluing locus.

By equivariant Novikov additivity \cite[Proposition~7.1, p.~588]{AS1968}, we have $\Sign(g,\mathcal{Z})=\Sign(g,V)-\Sign(g,\cP)$. The cohomological convention there gives the same real character by Poincaré duality and invariance of real orthogonal traces under inversion. Every fixed point of $g$ in $\mathcal{Z}$ lies in a preserved model inside $\ov{\cP}$, with tangent coordinates $(u,v)$ rotated by $(\theta_j(g),-\theta_j(g))$ in turns. By the Atiyah--Singer $G$-signature theorem \cite[Theorem~6.12, p.~582 and Proposition~6.18, p.~585]{AS1968}, each isolated fixed point in the complex orientation of $\C_u\oplus\C_v$ contributes $-\cot(\pi\theta_j(g))\cot(-\pi\theta_j(g))=+\cot^2(\pi\theta_j(g))$; accounting for the orientation of $\ov{\cP}$ (reversed complex orientation $-\cX_N$ of $|K_j|=K_j$ points when $K_j>0$, and positive complex orientation $-\ov{\cX}_N$ of $|K_j|=-K_j$ points when $K_j<0$), the $|K_j|$ fixed points in model $j$ contribute $-K_j\cot^2(\pi\theta_j(g))$ in both sign cases. Thus
\[
  \Sign(g,V)+\sum_{j:\,g(A_j)=A_j}(K_j-\sgn K_j)-R=-\sum_{j:\,g(A_j)=A_j}K_j\cot^2\big(\pi\theta_j(g)\big).
\]
Using $1+\cot^2=\csc^2$, $|\Sign(g,V)|\le b_2(V)$, $|\sum\sgn K_j|\le J$, and $|R|\le b_0(Y)+2J$ yields \eqref{eq:bound}.
\end{proof}

\section{Separating the depths}\label{sec:twist}

Return to the finite nilpotent cover $W\to Z$ of Section~\ref{sec:labels}. Fix any collar $e_0$ with $B_0=B_{e_0}\ne 0$, and let $\ell$ be the set of collars $e$ satisfying $0\ne B_e\in k B_0$.

\begin{proposition}\label{prop:twist}
For every integer $\xi$ with $1\le\xi<p$, one has
\begin{equation}\label{eq:csc}
  \sum_{e\in\ell}\delta_e\csc^2(\pi n_e\xi/p)=0.
\end{equation}
Consequently, for every depth $d\ge 1$,
\begin{equation}\label{eq:depth}
  \sum_{e\in\ell,\,d_e=d}\delta_e=0.
\end{equation}
\end{proposition}
\begin{proof}
Let $H=\langle B_0\rangle\subset C$, a central cyclic subgroup of order~$p$ in $\wh{G}$. The element $\hat{t}^S\in\wh{G}$ has height $m_1=S p^r$ in units of $t$ (divisible by $S$) and acts on $\partial W=Y\times\R$ by $(y,r)\mapsto(\psi_1(y),r+m_1)$, where $\psi_1\colon Y\to Y$ covers $\tau^{m_1}$ and commutes with $C$ (hence with $H$). Off the open collar annuli, $\tau^{m_1}$ is the identity by Lemma~\ref{lem:pages}(1), so $\psi_1$ restricts on the compact finite cover $Y_{\mathrm{off}}\to L_{\mathrm{off}}$ to a deck-fiber permutation of finite order. Replacing $\hat{t}^S$ by a positive power $\vartheta=(\hat{t}^S)^{k_2}$ (updating $m=k_2 m_1>0$ and $\psi=\psi_1^{k_2}$), we arrange that $\psi$ is the identity on $Y_{\mathrm{off}}$.

Because $\partial\wt{A}\subset Y_{\mathrm{off}}$ is fixed pointwise by $\psi$, $\psi$ preserves every connected component $\wt{A}\subset Y$ above every annulus $A_{e,i}\subset L$. Path lifting along the core of $A_{e,i}$ shows that $\Stab_G(\wt{A})=\langle z_e\rangle$ has order $o_e=\ord(z_e)\in\{1,p\}$, so $\wt{A}\to A_{e,i}$ has degree $o_e$ and $A_{e,i}$ has $|G|/o_e$ lifts in $Y$. In lifted circle coordinates $(\wt{x},s)\in(\R/\Z)\times[0,1]$ with $x=o_e\wt{x}\bmod 1$, lifting $\tau^m(x,s)=(x-\frac{m}{n_e}g_e(s),s)$ using $\psi|_{s=0}=\mathrm{id}$ gives $\psi(\wt{x},s)=(\wt{x}+F_e(s)\bmod 1,s)$ where $F_e(s)=-\frac{m}{n_e o_e}(g_e(s)-g_e(0))$ vanishes near $s=0$. Since $\psi|_{s=1}=\mathrm{id}$ as well, $F_e(1)$ is an exact integer
\begin{equation}\label{eq:lift}
  k_e=-\frac{m\delta_e}{n_e o_e}\in\Z,
\end{equation}
retaining the full rational shear difference $\delta_e=g_e(1)-g_e(0)$.

For each integer $q\ge 1$, form the finite cover $V_q=W/\langle\vartheta^q\rangle$ of $X'$ (the projecting subgroup has finite index in $\Z$ and $G$ is finite). It is a compact connected oriented topological four-manifold with boundary $\partial V_q=(Y\times\R)/(y,r)\sim(\psi^q(y),r+qm)\cong M_{\psi^{-q}}$ carrying twists $-q k_e$. Because $H\subset C$ is central in $\wh{G}$ and has height~$0$ whereas $\vartheta^q$ has positive height, $H$ descends to a free orientation-preserving action on $V_q$. In the rational Wang sequence of the infinite cyclic cover $W\to V_q$, Lemma~\ref{lem:finite} gives the $q$-independent bound
\[
  b_2(V_q)\le b_2(W)+b_1(W)<\infty,
\]
while $Y$, $b_0(Y)$, and the total number $J$ of lifted annuli in $Y$ are independent of $q$. Deck maps take lifted annuli to lifted annuli by translations in the lifted coordinates. On each annulus the twist profile is $F_e(s)/k_e$, with $k_e\ne 0$ by \eqref{eq:lift}. Under the displayed boundary identification $H$ acts on the $Y$ factor alone, by the smooth covering action. Applying Lemma~\ref{lem:sign} to $(V_q,M_{\psi^{-q}})$, dividing by $q$, and letting $q\to\infty$ yields
\[
  \sum_{\wt{A}:\,g(\wt{A})=\wt{A}}k_{e(\wt{A})}\csc^2\big(\pi\theta_{\wt{A}}(g)\big)=0
\]
for every $1\ne g\in H$, where $e(\wt{A})$ denotes the collar below $\wt{A}$.

For $1\le\xi<p$, the element $g=\xi B_0$ belongs to $\Stab_G(\wt{A})=\langle z_e\rangle$ if and only if $0\ne B_e\in k B_0$, that is, $e\in\ell$ (so $o_e=p$). If $B_e=u B_0\ne 0$ ($u\in k^\times$), then $\sum_{v\in\cN}(1_{\cN_e}(v)-u 1_{\cN_{e_0}}(v))\eta_v=0$, so $1_{\cN_e}-u 1_{\cN_{e_0}}$ is constant on each block of $\Pi$ by \eqref{eq:kernel}. Since $B_e\ne 0$, some block $\beta\in\Pi$ meets both $\cN_e$ and $\cN\setminus\cN_e$; subtracting the values of $1_{\cN_e}-u 1_{\cN_{e_0}}$ at a node in $\beta\cap\cN_e$ and a node in $\beta\setminus\cN_e$ gives $1\in\{u,-u,0\}$ (as $1_{\cN_{e_0}}$ takes values in $\{0,1\}$), forcing $u=\pm 1$. By Lemma~\ref{lem:label}, $z_e=\pm B_0/n_e$ translates $\wt{x}$ by $\pm 1/p$, so $g=\xi B_0=\pm n_e\xi z_e$ translates $\wt{x}$ by $\theta_{\wt{A}}(g)\equiv\pm n_e\xi/p\pmod 1$, where the sign disappears in $\csc^2$. Summing over the $|G|/p$ lifts above each of the $n_e$ annuli $A_{e,i}$ gives combined weight
\[
  n_e\cdot\frac{|G|}{p}\cdot k_e=-\frac{m|G|}{p^2}\delta_e,
\]
canceling $n_e$ in the coefficient while preserving $n_e$ inside the angle, and dividing by $-m|G|/p^2\ne 0$ proves \eqref{eq:csc}.

Finally, set $\Delta_d=\sum_{e\in\ell,\,d_e=d}\delta_e$ for $d\in\cD$, and substitute $z=\exp(2\pi i c\xi/p)$ into \eqref{eq:csc}. Since $n_e=c d_e$ and $\csc^2(\pi n_e\xi/p)=-4 z^{d_e}/(1-z^{d_e})^2$ (noting $c d_e\mid S\implies p\nmid c d_e$, so $z^{d_e}\ne 1$), \eqref{eq:csc} says that $\sum_{d\in\cD}\Delta_d z^d/(1-z^d)^2=0$ at all $p-1$ primitive $p$-th roots of unity (as $p\nmid c$). Restricting to $\cD'=\{d\in\cD:\Delta_d\ne 0\}$, suppose $\cD'\ne\varnothing$ and let $d_{\max}=\max\cD'$. Clearing denominators gives the polynomial $Q(Z)=\sum_{d\in\cD'}\Delta_d Z^d\prod_{d'\in\cD'\setminus\{d\}}(1-Z^{d'})^2\in\Q[Z]$ of degree strictly less than $2\sum_{d\in\cD}d<p-1$ by \eqref{eq:prime}, which vanishes at $p-1$ distinct points and is therefore identically zero. Evaluating $Q(\zeta)=0$ at a primitive $d_{\max}$-th root of unity $\zeta\in\C^\times$ ($\zeta=1$ if $d_{\max}=1$) leaves $0=\Delta_{d_{\max}}\prod_{d'\in\cD'\setminus\{d_{\max}\}}(1-\zeta^{d'})^2\ne 0$ since $1\le d'<d_{\max}$, a contradiction. Thus $\cD'=\varnothing$, proving \eqref{eq:depth}.
\end{proof}

Before turning to the general forest induction, we record the two-term obstruction answering Miller's Problem~4.7 \cite{Miller2023}.

\begin{proposition}\label{prop:miller-direct}
For every nontrivial torus knot $T$ and every integer $a\ge 2$, the connected sum $C_{a,1}(T)\cs C_{a,1}(-T)$ is not rationally slice, whereas $C_{a,1}(T\cs -T)$ bounds a smooth ribbon disk in $B^4$.
\end{proposition}
\begin{proof}
Write $T=T_{p_1,q_1}$ with $p_1\ge 2$, $|q_1|\ge 2$, $\gcd(p_1,q_1)=1$. Suppose $C_{a,1}(T)\cs C_{a,1}(-T)$ were rationally slice. Its forest $(a,1)[(p_1,q_1)[\varnothing]]\sqcup(a,1)[(p_1,-q_1)[\varnothing]]$ has outer planar roots and exactly two nonplanar nodes $v_1,v_2$, both at depth $a$ with nonempty spectrum $\cT(p_1,q_1)$. Neither node can form a singleton block of $\Pi$ by \eqref{eq:parity}, so $\Pi=\{\{v_1,v_2\}\}$ is a single two-element block. By \eqref{eq:kernel}, $\eta_{v_1}=-\eta_{v_2}\ne 0$. At depth $d=1$, the only collars in the forest are the two root entries, whose nonplanar sets $\{v_1\}$ and $\{v_2\}$ give $B_{e_1}=\eta_{v_1}$ and $B_{e_2}=\eta_{v_2}=-B_{e_1}\ne 0$, so both belong to the same line $\ell$ and each has $\delta_e=1/(a\cdot 1)=1/a$. Equation~\eqref{eq:depth} at $d=1$ reads $1/a+1/a=2/a=0$, a contradiction. Meanwhile $C_{a,1}(T\cs -T)$ is smoothly ribbon by Proposition~\ref{prop:ribbon-reduction}.
\end{proof}

\section{Recovery of the reduced forest}\label{sec:recovery}

To deduce $\rho(\cF)=\varnothing$ in general from \eqref{eq:parity} and \eqref{eq:depth}, call a subset $D\subseteq\cN$ \emph{closed} if it is a union of blocks of $\Pi$ (equivalently, $1_D$ is constant on every block). For nonclosed subsets $D,D'\subseteq\cN$, write $D\sim D'$ if either $1_D-1_{D'}$ or $1_D+1_{D'}$ is constant on every block of $\Pi$ as a $\Z$-valued function. Because $1_D-1_{D'}$ takes values in $\{-1,0,1\}$ and $1_D+1_{D'}$ takes values in $\{0,1,2\}$, constancy over $\Z$ and constancy modulo the odd prime $p\ge 3$ coincide identically. By \eqref{eq:kernel} and the sign calculation $u=\pm 1$ in the proof of Proposition~\ref{prop:twist}, we have $B_e=0$ if and only if $\cN_e$ is closed, and $0\ne B_e\in k B_{e'}$ if and only if the nonclosed sets $\cN_e$ and $\cN_{e'}$ satisfy $\cN_e\sim\cN_{e'}$. Equivalently, nonclosed sets are equivalent when their indicator classes modulo block constants agree up to one global sign. This makes transitivity explicit. If no collar represents such a class, its sum is empty. Equation~\eqref{eq:depth} therefore translates into the purely combinatorial condition
\begin{equation}\label{eq:comb}
  \sum_{\substack{e:\,\cN_e\sim D\\ d_e=d}}\delta_e=0\qquad\text{for every nonclosed }D\subseteq\cN\text{ and every }d\ge 1.
\end{equation}

Two elementary properties of $\sim$ will be used repeatedly. Let $A,B\subseteq\cN$ be nonclosed with $A\sim B$, and choose a block $\beta\in\Pi$ split by $A$, with $x\in\beta\cap A$ and $y\in\beta\setminus A$:
\begin{enumerate}
\item If $A\subseteq B$ (nested), then $(1_A+1_B)(x)=2>1\ge(1_A+1_B)(y)$, so $1_A+1_B$ is not constant on $\beta$; hence $1_B-1_A$ must be constant on every block.
\item If $A\cap B=\varnothing$ (disjoint), then $(1_A-1_B)(x)=1>0\ge(1_A-1_B)(y)$, so $1_A-1_B$ is not constant on $\beta$; hence $1_A+1_B$ must be constant on every block (which takes value~$1$ on every split block and $0$ or $1$ elsewhere, making $A\sqcup B$ closed). Moreover, three pairwise disjoint nonclosed sets $A_1,A_2,A_3$ cannot be mutually equivalent, for otherwise $(1_{A_1}+1_{A_2})+(1_{A_1}+1_{A_3})-(1_{A_2}+1_{A_3})=2\cdot 1_{A_1}$ would be constant on every block over $\Z$, contradicting that $A_1$ is nonclosed.
\end{enumerate}

\begin{lemma}\label{lem:restriction}
Let $\cG$ be a subcollection of sibling trees in $\cF$ (either root trees at depth~$1$ or children of a single parent node) whose nonplanar node set $\cN(\cG)$ is closed in $\Pi$. If \eqref{eq:parity} and \eqref{eq:comb} hold for $(\cF,\Pi)$, then they also hold for $\cG$ alone (after dividing all depths in $\cG$ by its common root depth $d_0$) and for the forest $\cF\setminus\cG$ obtained by deleting $\cG$, with the respective restricted partitions. If $\rho(\cG)=\varnothing$, then $\rho(\cF)=\rho(\cF\setminus\cG)$.
\end{lemma}
\begin{proof}
Because $\cN(\cG)$ is closed, every block of $\Pi$ lies wholly inside $\cN(\cG)$ or wholly inside $\cN\setminus\cN(\cG)$. Every collar $e$ inside $\cG$ has $\cN_e\subseteq\cN(\cG)$ (hence splits only blocks inside $\cN(\cG)$), whereas every collar $e'$ of $\cF\setminus\cG$ sees either all of $\cN(\cG)$ or none of it (hence is constant on every block inside $\cN(\cG)$ and, when nonclosed, splits only blocks outside $\cN(\cG)$). Thus no nonclosed collar set of $\cG$ can be $\sim$-equivalent to one of $\cF\setminus\cG$, and within each side $\sim$-equivalence agrees with equivalence under the restricted partition, preserving \eqref{eq:comb} on both $\cG$ and $\cF\setminus\cG$. Dividing all depths in $\cG$ by $d_0$ reindexes \eqref{eq:comb} and preserves \eqref{eq:parity} because $\lambda\mapsto\lambda^{d_0}$ is surjective on complex roots of unity. The final assertion follows immediately from Definition~\ref{def:forest-reduction}.
\end{proof}

\begin{proposition}\label{prop:recover}
Every cable forest $\cF$ whose nonplanar node set $\cN$ admits a partition $\Pi$ satisfying \eqref{eq:parity} and \eqref{eq:comb} has empty reduction $\rho(\cF)=\varnothing$.
\end{proposition}
\begin{proof}
We induct on the total number of nodes of $\cF$, counting planar nodes as well as nonplanar ones. The base case $\cF=\varnothing$ is immediate. Call the trees of $\cF$ at depth~$1$ its \emph{root trees}.

\smallskip\noindent\emph{Step 1: Closed root trees.}
Suppose a root tree $(a,b)[\cG]$ has a nonplanar root $r$ ($a\ge 2$, $|b|\ge 2$, $\gcd(a,b)=1$). Pick prime divisors $u\mid a$ and $v\mid |b|$ ($u\ne v$), and let $\lambda\in\C^\times$ be a primitive $(uv)$-th root of unity. At the root ($d_r=1$), $\lambda\in\cT(a,b)$. At every strict descendant $w$ of $r$, $a\mid d_w$ implies $u\mid d_w$, so $\lambda^{d_w}$ has multiplicative order $1$ or the prime $v$; neither order can occur in any spectrum $\cT(a_w,b_w)$, since $v\mid a_w|b_w|$ implies $v\mid a_w$ or $v\mid |b_w|$. Thus within the root tree's nonplanar set $\cN_{\mathrm{in}}=\{r\}\sqcup\cN(\cG)$, only $r$ satisfies $\lambda^{d_w}\in\cT(a_w,b_w)$; by evenness \eqref{eq:parity}, the block of $r$ must meet $\cN\setminus\cN_{\mathrm{in}}$, so $\cN_{\mathrm{in}}$ cannot be closed.

Consequently, if any root tree $(a,b)[\cG]$ has closed entry set $\cN_{\mathrm{in}}$, its root must be planar ($|b|=1$), so $\cN(\cG)=\cN_{\mathrm{in}}$ is closed. By Lemma~\ref{lem:restriction} and the induction hypothesis on $\cG$ (which has strictly fewer nodes), $\rho(\cG)=\varnothing$, so $(a,\pm 1)[\cG]$ reduces to $\varnothing$; Lemma~\ref{lem:restriction} and induction on $\cF\setminus\{(a,b)[\cG]\}$ then give $\rho(\cF)=\varnothing$. We may therefore assume that every root tree of $\cF$ has nonclosed entry set.

\smallskip\noindent\emph{Step 2: Depth-one pairing.}
At depth $d=1$, the only collars in $\cF$ are the entries of the root trees (all exits and descendant collars have depth $\ge 2$). Their sets $\cN_{\mathrm{in}}$ are pairwise disjoint and nonclosed, so at most two can belong to any $\sim$-equivalence class, while an unpartnered entry has $\delta_{\mathrm{in}}=1/(ab)\ne 0$. Hence \eqref{eq:comb} at $d=1$ partitions the root trees into pairs $(a,b)[\cG]$ and $(a',b')[\cG']$ with closed union and
\begin{equation}\label{eq:opposite}
  ab=-a'b'.
\end{equation}
If there is more than one pair, Lemma~\ref{lem:restriction} and induction apply to each closed pair separately. Assume henceforth that $\cF$ consists of a single pair $(a,b)[\cG]\sqcup(a',b')[\cG']$ satisfying \eqref{eq:opposite}.

\smallskip\noindent\emph{Step 3: Equal windings ($a=a'$).}
Then $b'=-b$. If $|b|\ge 2$, the two roots $r,r'$ are nonplanar, and the prime-product root $\lambda$ of Step~1 hits $r$ and $r'$ and no node of $\cG\sqcup\cG'$, forcing $r$ and $r'$ into the same block $\beta_0\in\Pi$ by \eqref{eq:parity}. Delete $r$ and $r'$ from $\beta_0$ (omitting $\beta_0\setminus\{r,r'\}$ if empty) to form a partition $\Pi'$ of $\cN'=\cN(\cG)\sqcup\cN(\cG')$; since $\cT(a,b)=\cT(a,-b)$ and $d_r=d_{r'}=1$, \eqref{eq:parity} survives on $\Pi'$. (If $|b|=1$, both roots are planar, $\cN'=\cN$, and $\Pi'=\Pi$.)

For every subset $S\subseteq\cN$, put $\ov{S}=S\cap\cN'$. Restricting block-constant functions from $\Pi$-blocks to $\Pi'$-blocks shows that $\Pi$-closed sets restrict to $\Pi'$-closed sets, and if $S_1\sim_\Pi S_2$ are $\Pi$-nonclosed then either $\ov{S}_1,\ov{S}_2$ are both $\Pi'$-closed or $\ov{S}_1\sim_{\Pi'}\ov{S}_2$. Note that every collar $e$ of $\cF$ at depth $d\ge a>1$ already satisfies $\cN_e\subseteq\cN'$ ($\ov{\cN}_e=\cN_e$). Therefore, at any fixed depth $d\ge a$, each $\sim_{\Pi'}$-equivalence class of $\Pi'$-nonclosed collar sets of $\cF$ is a disjoint union of entire $\sim_\Pi$-equivalence classes, so its total $\delta_e$-sum in $\cF$ vanishes by summing \eqref{eq:comb}. At depth $d=a$, the two root exits have sets $\cN(\cG)$ and $\cN(\cG')=\cN'\setminus\cN(\cG)$ summing to $1_{\cN'}$ and opposite twists $-a/b$ and $-a/(-b)=+a/b$; hence they are either both $\Pi'$-closed or lie in the same $\sim_{\Pi'}$-class with canceling twists. Removing the two root entries ($d=1$) and two root exits ($d=a$) and dividing remaining depths by $a$ leaves $\cG\sqcup\cG'$ satisfying \eqref{eq:parity} and \eqref{eq:comb} under $\Pi'$. By induction (two fewer total nodes), $\rho(\cG\sqcup\cG')=\varnothing$, so $\rho(\cG')=-\rho(\cG)$, and $(a,b)[\cG]$ cancels $(a,-b)[\cG']$ (or both erase if $\rho(\cG)=\varnothing$ and $|b|=1$).

\smallskip\noindent\emph{Step 4: Unequal windings ($a<a'$).}
At depth $d=a$, the second tree $(a',b')[\cG']$ has no collars (its entry has depth~$1$ and all other collars have depth $\ge a'>a$), while the first tree contributes only its root exit $e_{\mathrm{out}}$ ($\cN_{e_{\mathrm{out}}}=\cN(\cG)$, $\delta_{e_{\mathrm{out}}}=-a/b$) and the root entries $E_1,\dots,E_m\subseteq\cN(\cG)$ of $\cG$ (pairwise disjoint subsets nested in $\cN(\cG)$). Suppose $\cN(\cG)$ were $\Pi$-nonclosed. By Property~(1) of $\sim$, any root entry $E_i\sim_\Pi\cN(\cG)$ has $1_{\cN(\cG)}-1_{E_i}$ constant on blocks; two distinct matches $E_i,E_j$ would make $1_{E_j}-1_{E_i}$ constant on blocks, contradicting Property~(2) for disjoint nonclosed sets. Thus at most one root entry of $\cG$, say of parameters $(s,t)$ ($s\ge 2$, $\gcd(s,t)=1$), could match $\cN(\cG)$ at depth~$a$; equation~\eqref{eq:comb} would then read either $-a/b=0$ or $-a/b+1/(st)=0$, the latter giving $b=ast$ and $a\mid b$, both impossible.

Hence $\cN(\cG)$ is $\Pi$-closed. By Lemma~\ref{lem:restriction} and induction, $\rho(\cG)=\varnothing$ and deleting $\cG$ preserves the reduction and both tests, leaving $(a,b)[\varnothing]\sqcup(a',b')[\cG']$. Because $(a,b)[\cG]$ had nonclosed entry set while $\cN(\cG)$ is closed, the first root $r$ must be nonplanar ($|b|\ge 2$). Deletion has removed whole blocks only, so each remaining root entry still splits a block. Now $(a,b)[\varnothing]$ has no collars at depth $a'$, so repeating the exact same argument at depth $d=a'$ shows that $\cN(\cG')$ is closed, $\rho(\cG')=\varnothing$, and the second root $r'$ is also nonplanar ($|b'|\ge 2$). Deleting $\cG'$ leaves two nonplanar terminals $(a,b)[\varnothing]$ and $(a',b')[\varnothing]$ forming a single two-node block $\{r,r'\}$, so $\cT(a,b)=\cT(a',b')$ by \eqref{eq:parity} and $N=a|b|=a'|b'|$ by \eqref{eq:opposite}. Since $a\ge 2$, $|b|\ge 2$, and $\gcd(a,b)=1$, each prime power $q^k\parallel N$ divides one member of $\{a,|b|\}$ (and of $\{a',|b'|\}$) exclusively, and for any two distinct prime divisors $q_1\ne q_2$ of $N$, a primitive $(q_1 q_2)$-th root of unity belongs to $\cT(a,b)$ if and only if $q_1$ and $q_2$ divide opposite members of $\{a,|b|\}$. Hence $\{a,|b|\}=\{a',|b'|\}$; with $\sgn(b)=-\sgn(b')$ from \eqref{eq:opposite}, the two normalized terminals are opposite and cancel.
\end{proof}

Combining Lemma~\ref{lem:partition}, Proposition~\ref{prop:twist}, and Proposition~\ref{prop:recover} proves $(1)\Rightarrow(2)$ of Theorem~\ref{thm:main}; together with Proposition~\ref{prop:ribbon-reduction}, this completes the proof of Theorem~\ref{thm:main}.

\section{Verification and reproducibility}\label{sec:checks}

\subsection*{What has been checked in Lean}
The general classification and its geometric inputs are proved on paper. Two private Lean~4.34.1 archives contain related results. The archived reports record replay from compiled objects in an empty kernel with the usual foundational axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. These records concern the indicated developments at their own versions. The public record \cite{Memarzanjany2026} concerns earlier work.

\emph{A particular defect.} In the namespace \texttt{Frontier.CablingNonAdditive}, the theorem \texttt{pair} constructs, for each natural number $a\ge2$, representatives $J,L$ of the trefoil and cinquefoil, a sum $S$ and three oriented zero-framed $(a,1)$-cables, together with a knot representing
\[
 C_{a,1}(S)\cs -C_{a,1}(J)\cs -C_{a,1}(L)
\]
which admits no locally flat disk in a topological rational homology ball. The theorem \texttt{nonAdditive} forgets the prescribed types. This proof uses a trace on a surface. The related formal ribbon predicate requires boundary transversality. Here we choose orthogonal collars. A separate file defines the full tree and two-term targets as propositions \texttt{TheoremB} and \texttt{TheoremA} in \texttt{CablesOpus56.Targets}. It proves the implication \texttt{A\_of\_B} and the relevant erasure and non-erasure tests. The implication requires the full tree target as a hypothesis. The pair theorem alone gives neither Proposition~\ref{prop:miller-direct} nor the assertion about every pair in Corollary~\ref{cor:miller}.

\emph{Conditional algebra.} The second archive contains pair-cancellation disks, rational-function pole separation, and abstract recovery results. For example, \texttt{recovery} in \texttt{Frontier.RationalC29Recovery} assumes a legal construction in a commutative monoid and tests at all the required orders. The subsequent \texttt{certificate} in \texttt{Frontier.RationalC30Certificate} requires matching boundary data, block indicators and measured equations. Applying these results here would require instantiating the construction and its erasure relation, aggregating the signed classes into the cut classes used there, and supplying the geometric data. A separate auxiliary file checks an abstract self-annihilator argument, orbit averaging, and the strict sine estimate for $a\ge2$ and $\sin x\ne0$. It has a record of elaboration only.

In particular the general open book, covering construction for a disk, equivariant filling, stable smoothing, signature calculation and ribbon perturbation are outside the scope of these checks. The files do not supply a Lean derivation of Theorem~\ref{thm:main} or an identification of the three concordance subgroups.

\subsection*{Finite tests and access}
The computational files and replay logs for these checks are held privately. The following describes optional diagnostics in the Python~3 script \texttt{checks.py}. None is needed to reproduce the proofs. Take the four alphabets
\[
\begin{aligned}
&\{(2,1),(2,3),(3,2),(6,1)\},\quad \{(3,2),(2,3),(2,1),(3,1)\},\\
&\{(3,4),(4,3),(3,1),(12,1)\},\quad \{(2,15),(3,10),(5,6),(3,5),(2,5)\},
\end{aligned}
\]
allowing both signs of the second coordinate. The \texttt{small} test enumerates forests with one through four nodes in each alphabet, stopping at three for the fourth alphabet. In $75\,265$ cases counted across alphabets, $8\,051$ reduced to empty. The \texttt{chains} test pairs chains of lengths one through three over the second alphabet within each spectral parity class, without ordering the two chains and allowing repetition. Of $13\,108$ pairs, $6\,390$ reduced to empty. In both tests the same cases passed the search for a partition satisfying \eqref{eq:parity} and \eqref{eq:comb}, using exact rational shears. The \texttt{mutations} test gives false positives on discarding parity, reducing turns modulo one or combining depths. The \texttt{signs} test includes numerical examples of signature weights on the complex projective plane and exact definiteness checks for the negative $A_{N-1}$ matrices with $2\le N\le8$.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}